\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[a4paper,textwidth=160mm,textheight=252mm,centering]{geometry}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{solidink}{RGB}{55,72,87}
\definecolor{region}{RGB}{222,234,239}
\definecolor{accent}{RGB}{147,65,19}
\definecolor{sea}{RGB}{0,98,105}
\tikzset{body/.style={fill=solidink!21,draw=solidink,line width=.6pt},
 guide/.style={densely dashed,draw=solidink!85,thin},
 flow/.style={-{Stealth[length=1.8mm]},line width=.75pt,draw=sea},
 dim/.style={{Stealth[length=1.2mm]}-{Stealth[length=1.2mm]},thin,draw=accent}}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdfauthor={YUANYANG HU},pdftitle={Propagation and blocking of bistable fronts through a perforated wall with spectral fractional diffusion}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\numberwithin{equation}{section}
\numberwithin{figure}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Om}{\overline\Omega}
\newcommand{\mathbox}[1]{\mathord{\vphantom{\int}#1}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Lip}{Lip}
\allowdisplaybreaks[2]
\date{1 January 2027}
\title[Fractional fronts through a perforated wall]{Propagation and blocking of bistable fronts\\through a perforated wall with spectral fractional diffusion}
\author{YUANYANG HU}
\makeatletter
\renewcommand{\@setauthors}{%
  \par\addvspace{12pt}%
  \begingroup
    \centering
    \normalsize\authors\par
    \vspace{4pt}%
    \footnotesize
    SCHOOL OF MATHEMATICS AND STATISTICS, HENAN UNIVERSITY\par
    475004 KAIFENG, CHINA\par
  \endgroup
  \addvspace{12pt}%
}
\makeatother
\begin{document}
\begin{abstract}
We study a bistable equation with the spectral fractional Neumann Laplacian in the presence of a perforated wall. For every $0<s<1$ the least stationary solution approaching one on the left tends uniformly to zero or one on the right, with an algebraic bound independent of the wall. We give geometric conditions for propagation, blocking and incomplete invasion. We construct a sequence of blocking walls converging in Hausdorff distance to a wall that permits propagation. For $s>1/2$ a prescribed incoming wave determines a unique entire solution increasing to the least stationary solution. For $s\le1/2$ a wall that coincides with a solid slab outside a bounded set forces a positive error in the prescribed phase.
\end{abstract}
\maketitle

\section{Introduction and main results}

Can a bistable front pass through some parts of a wall and remain blocked behind others, arbitrarily far from the wall? For the fractional power of the Neumann Laplacian the answer is determined by the stable stationary solutions in the whole space. We prove that a single state is selected uniformly beyond the wall. We then give geometric conditions selecting each state.

Let $N\ge2$, $x=(x_1,y)\in\R\times\R^{N-1}$ and $M>0$. A wall is a closed set $K$ such that
\begin{equation}\label{slab}
 K\subset[0,M]\times\R^{N-1},\qquad
 \Omega=\R^N\setminus K\ \text{is connected}.
\end{equation}
We assume that $\partial\Omega$ is uniformly smooth. More precisely, in balls of one fixed radius about boundary points the domain is given, after a rigid motion, by one side of a smooth graph with uniform bounds on each derivative. The radius and the bounds may depend on $K$. We write $\nu$ for the outer normal of $\Omega$, $B_r(x)$ for the open ball, $B_r=B_r(0)$ and $B'_r(y)$ for a ball in $\R^{N-1}$. Lebesgue measure in the ambient dimension is denoted by $|\cdot|$.

Fix $0<s<1$. The form $\int_\Omega|\nabla h|^2\,dx$ with domain $H^1(\Omega)$ defines the nonnegative Neumann Laplacian $H$ on $L^2(\Omega)$. Write
\[
 \mathbox{A=H^s},\qquad T_r=\exp(-rH),\qquad P_t=\exp(-tA)
 \quad\text{for }r,t>0 .
\]
For bounded data we take the Neumann heat evolution $T_r$ and average in $r$ by subordination. Thus, for the positive random variable $S_t$ specified by its Laplace transform,
\begin{equation}\label{sub}
 \E e^{-\lambda S_t}=e^{-t\lambda^s},\qquad P_t h=\E T_{S_t}h
 \quad\text{for }\lambda\ge0,\ t>0 .
\end{equation}
In particular the heat flow reflects at the surface of every opening before the averaging in \eqref{sub}.

Assume $f\in C^1([0,1])$ and, for some $0<\theta<1$,
\begin{equation}\label{bist}
 \begin{gathered}
 f(0)=f(\theta)=f(1)=0,\quad f'(0)<0,\quad f'(\theta)>0,\quad f'(1)<0,\\
 f(r)<0\ \text{for }0<r<\theta,\qquad
 f(r)>0\ \text{for }\theta<r<1,\qquad \int_0^1f(r)\,dr>0.
 \end{gathered}
\end{equation}
Extend $f$ linearly on the two complementary rays with slopes $f'(0)$ and $f'(1)$ and put $F(b)=\int_0^b f(r)\,dr$ for $b\in\R$. Let $D_s=(-\partial_z^2)^s$ on $\R$, with symbol $|\xi|^{2s}$ in the Fourier convention $e^{-iz\xi}$. By the smooth wave theorem of Gui and Zhao~\cite{GZ} and the approximation in Lemma~\ref{waveexist}, there is a unique pair $(c,\phi)$ with $c>0$ and
\begin{equation}\label{wave}
 \begin{gathered}
 D_s\phi-c\phi'=f(\phi),\qquad \phi'<0\quad\text{on }\R,\\
 \phi(-\infty)=1,\qquad \phi(0)=\theta,\qquad\phi(+\infty)=0 .
 \end{gathered}
\end{equation}
The direction of propagation is that of increasing $x_1$.

For an interval $I\subset\R$ consider the equation
\begin{equation}\label{pde}
 \partial_t u+Au=f(u)\quad\text{for }t\in\operatorname{int} I,\ x\in\Omega.
\end{equation}
By a solution of \eqref{pde} we mean a measurable $u:I\times\Om\to[0,1]$ such that
\begin{equation}\label{mild}
 u(t,\cdot)=P_{t-a}u(a,\cdot)+\int_a^t P_{t-r}f(u(r,\cdot))\,dr
 \quad\text{for } a,t\in I,\ a<t .
\end{equation}
We take continuous representatives after the initial time. An entire solution has $I=\R$, and a stationary solution is a time-independent entire solution. The incoming condition is
\begin{equation}\label{incoming}
 \lim_{t\to-\infty}\sup_{x\in\Om}|u(t,x)-\phi(x_1-ct)|=0 .
\end{equation}

For the next theorem take $1/2<s<1$. It suffices to assume $K\subset\{x_1\ge0\}$, with $\Omega$ connected and $\partial\Omega$ uniformly smooth.

\begin{theorem}\label{entire}
Under \eqref{bist}, exactly one entire solution $u$ satisfies \eqref{incoming}. It satisfies $0<u<1$ and $\partial_tu>0$ on $\R\times\Om$. There are constants $C,T_*>0$, depending only on $N,s,f$, such that
\begin{equation}\label{past}
 \sup_{x\in\Om}|u(t,x)-\phi(x_1-ct)|\le C|t|^{1-2s}
 \quad\text{for }t\le-T_* .
\end{equation}
\end{theorem}

We now assume \eqref{slab}. For every $0<s<1$ we can select a stationary solution by its behaviour on the left. Let $\mathcal V$ be the set of stationary solutions $w$ satisfying
\begin{equation}\label{left}
 \lim_{r\to\infty}\sup_{x\in\Om,\ x_1<-r}|1-w(x)|=0 .
\end{equation}
Since $1\in\mathcal V$, we may define
\begin{equation}\label{v}
 v(x)=\inf_{w\in\mathcal V}w(x)\quad\text{for }x\in\Om.
\end{equation}
We prove that $v\in\mathcal V$ and $v>0$ for every $0<s<1$. For $1/2<s<1$ the solution $u$ of Theorem~\ref{entire} increases to $v$ locally uniformly on $\Om$ as $t\to\infty$. For all exponents the same stationary state is reached from initial functions specified in Theorem~\ref{data}.

\subsection*{The two possible limits}
We call the uniform limit $v(x_1,y)\to1$ as $x_1\to+\infty$ propagation, and the corresponding uniform limit zero blocking. Complete invasion means $v\equiv1$ on $\Om$.

\begin{theorem}\label{dichotomy}
For every wall satisfying \eqref{slab} and every $0<s<1$, the function $v$ belongs to $\mathcal V$ and is strictly positive. For $1/2<s<1$ one has $u(t,\cdot)\uparrow v$ locally uniformly on $\Om$ as $t\to\infty$. There is exactly one $\ell\in\{0,1\}$ such that
\begin{equation}\label{rate}
 \sup_{y\in\R^{N-1}}\big(1-v(-d,y)+|v(M+d,y)-\ell|\big)
 \le C(1+d)^{-2s}\quad\text{for }d>0 .
\end{equation}
The constant $C$ depends only on $N,s,f$.
\end{theorem}

\begin{corollary}\label{closedwall}
Let $K_j$ and $K$ satisfy \eqref{slab} with the same $M$, and suppose $K_j\to K$ in Hausdorff distance. If each $K_j$ blocks propagation, then the corresponding profiles $v_j$ have locally uniformly convergent subsequences in $\Omega$. Every subsequential limit satisfies \eqref{rate} in the open half-spaces with $\ell=0$. If also $|(K_j\mathbin{\triangle}K)\cap B_R|\to0$ for every $R>0$, then $K$ blocks propagation.
\end{corollary}

The local measure condition holds, in particular, when the exteriors have a common interior ball radius. Indeed, fix $x\in\operatorname{int}K$ and $B_d(x)\subset K$. If $x$ belongs to infinitely many exteriors, Hausdorff convergence places their boundaries at distance $o(1)$ from $x$. The interior balls then contain balls of a fixed positive radius inside $B_d(x)$ disjoint from $K_j$, contradicting the same convergence. Off $K$, each point eventually lies outside $K_j$. Since $\partial K$ has measure zero, bounded convergence applies on each bounded set. The key assertion concerns the free operator $A_0=(-\Delta)^s$ on $\R^N$. A stationary solution $w:\R^N\to[0,1]$ of $A_0w=f(w)$, in the sense of \eqref{mild} with the free semigroup, is called stable if
\begin{equation}\label{stab0}
 \int_{\R^N} f'(w)\zeta^2\,dx\le \|(-\Delta)^{s/2}\zeta\|_2^2
 \quad\text{for all }\zeta\in C_c^\infty(\R^N).
\end{equation}

\begin{theorem}\label{stable}
Under \eqref{bist}, every stable stationary solution on $\R^N$ is identically zero or identically one.
\end{theorem}

The state $v$ also describes the limit of solutions starting from a sufficiently large region on the left. For an open set $O$ write $J_O$ for the Dirichlet Laplacian with form domain $H_0^1(O)$. In auxiliary domains we use $J_O^s$ with the same subordination convention as in \eqref{sub}, now starting from the Dirichlet heat semigroup. Write $J_R=J_{B_R}$. Define
\begin{equation}\label{leastR}
 \begin{split}
 \mathcal R={}&\{R>0:\ J_R^s\psi=f(\psi)\ \text{in }B_R
      \ \text{for some }\psi\in D(J_R^s),\ 0<\psi<1\},\\
 R_0={}&\inf\mathcal R .
 \end{split}
\end{equation}
For a solution at $R_0$ use its continuous zero extension to $\R^N$ and write $\psi_z(x)=\psi(x-z)$. Let $J_+$ be the Dirichlet Laplacian on $(0,\infty)$. We use the bounded stationary problem
\begin{equation}\label{half}
 J_+^s H_s=f(H_s)\quad\text{on }(0,\infty),\qquad
 H_s(0)=0,\quad 0<H_s<1\ \text{on }(0,\infty),\quad H_s(+\infty)=1
\end{equation}
in the mild sense, with $H_s$ extended by zero for nonpositive arguments. For measurable $u_0:\Omega\to[0,1]$ write $U(t,x;u_0)$ for the solution at time $t$ from $u_0$.

\begin{theorem}\label{data}
The radius $R_0$ is positive and belongs to $\mathcal R$. Every profile $\psi$ at $R_0$ is radial, strictly decreasing in the radius, and satisfies $\theta<\psi(0)<1$. Problem \eqref{half} has a unique solution, strictly increasing on $(0,\infty)$, and $H_s(-x_1)\le v(x)$ on $\Om$. For each such $\psi$,
\begin{equation}\label{initiallimit}
 U(t,\cdot;u_0)\to v\quad\text{locally uniformly on }\Om
 \quad\text{as }t\to\infty
\end{equation}
whenever $\psi_z\le u_0\le v$ almost everywhere for some $z_1\le-R_0$. In particular, \eqref{initiallimit} holds if
\[
 \psi_z(x)\le u_0(x)\le H_s(-x_1)
 \quad\text{for almost every }x\in\Omega,\quad\text{for some }z\text{ with }z_1<0 .
\]
For each $\max\psi<b<1$ there is $D_b>0$, depending only on $N,s,f,b$, such that the same conclusion holds when $\psi_z\le u_0\le b\ind_{\{x_1<-D_b\}}$ almost everywhere for some $z_1\le-R_0$.
\end{theorem}

\subsection*{Conditions for propagation}
For compact $E\subset\R^N$ put
\[
 \operatorname{cap}(E)=\inf\left\{\|h\|_{H^1(\R^N)}^2:
 h\in C_c^\infty(\R^N),\ h\ge1\ \text{in a neighbourhood of }E\right\}.
\]
The projection of $K$ on the transverse space is
$\Pi K=\{y:(x_1,y)\in K\text{ for some }x_1\in[0,M]\}$. It is closed by the boundedness of the interval.

For a closed set $K_{\rm ref}$ in the slab consider the condition
\begin{equation}\label{clearance}
 \begin{gathered}
 \gamma:[0,1]\to\R^N\ \text{is continuous},\qquad
 \gamma_1(0)<0,\quad \gamma_1(1)>M,\\
 \dist(\gamma(t),K_{\rm ref})\ge R_0\quad\text{for every }0\le t\le1 .
 \end{gathered}
\end{equation}
We use $\dist(x,\varnothing)=+\infty$. A closed set $K_0$ has zero capacity if $\operatorname{cap}(K_0\cap\overline B_r)=0$ for every $r>0$. For a sequence of sets $K_j$, $\limsup_j K_j$ denotes the set of limits of convergent sequences $x_{j_k}\in K_{j_k}$ with $j_k\to\infty$.

\begin{theorem}\label{tangent}
If \eqref{clearance} holds for $K_{\rm ref}=K$, then propagation occurs. More generally, suppose a sequence of walls $K_j$ satisfies \eqref{slab} with a common $M$ and
\[
 \limsup_j K_j\subset K_{\rm ref}\cup K_0 ,
\]
where $K_{\rm ref}$ satisfies \eqref{clearance} for some $\gamma$ and $K_0$ has zero capacity. Then propagation occurs for all sufficiently large $j$.
\end{theorem}

The next two tests can be applied to a single wall using only measurements in bounded sets.
\begin{theorem}\label{propagate}
There are $R>1$ and $\eta>0$ depending only on $N,s,f$, and $R'>0$ and $\eta'>0$ depending only on $N,s,f,M$, such that propagation occurs for every wall satisfying at least one of the following conditions.
\begin{enumerate}
\item[(i)] A continuous path $\gamma:[0,1]\to\R^N$ joins $\{x_1<-R\}$ to $\{x_1>M+R\}$ and satisfies
\begin{equation}\label{capacity}
 \operatorname{cap}(K\cap\overline B_R(\gamma(t)))<\eta
 \quad\text{for every }0\le t\le1 .
\end{equation}
\item[(ii)] The transverse projection satisfies
\begin{equation}\label{projection}
 |(\Pi K)\cap B'_{R'}(y_0)|<\eta'
 \quad\text{for some }y_0\in\R^{N-1}.
\end{equation}
\end{enumerate}
\end{theorem}

In (i), a path staying at distance greater than $R$ from $K$ gives zero capacity in \eqref{capacity}. Part (ii) permits many thin obstacles parallel to the direction of motion. For instance, if $\Pi K$ lies in a shrinking neighbourhood of a fixed closed null set in $\R^{N-1}$, then \eqref{projection} holds for all sufficiently small widths by continuity of measure on bounded sets.

\subsection*{Narrow passages and complete invasion}
Fix $0\le a<b\le M$. In the periodic case let $\Lambda$ be a full lattice of periods in $\R^{N-1}$ and use the quotient by $\{0\}\times\Lambda$ for the following sets and measures. In the other case we use $\Omega$ itself. Put
\[
 U=\Omega\cap\{a<x_1<b\},\qquad D=\Omega\cap\{x_1>b\}.
\]
Assume $D$ admits a linear extension to the ambient space bounded on both $L^2$ and $H^1$ with norms at most $C_D$. This holds, in particular, for a uniformly Lipschitz domain.

\begin{theorem}\label{blocking}
There is a constant $\lambda_0>0$, depending only on $N,s,f,C_D$ and, in the periodic case, $\Lambda$, such that blocking occurs if
\begin{equation}\label{narrow}
 \big(1+(b-a)^{-2}\big)|U|<\lambda_0 .
\end{equation}
\end{theorem}

Figure~\ref{figpass} shows three geometries in these criteria.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small]
 \foreach \u in {0,4.95,9.9}{
  \draw[guide] (\u-1.05,-1.62) to (\u-1.05,1.62);
  \draw[guide] (\u+1.05,-1.62) to (\u+1.05,1.62);
 }
 \foreach \v in {-1,1}{
  \begin{scope}[yscale=\v]
  \draw[body] (-1.05,1.58) to (-1.05,1.05) .. controls (-1.05,.79) and (-.94,.70) .. (-.67,.7) to (.67,.7) .. controls (.94,.7) and (1.05,.79) .. (1.05,1.05) to (1.05,1.58);
  \end{scope}
 }
 \draw[fill=region,draw=sea,line width=.7pt] (0,0) circle (.7);
 \draw[flow] (-2,0) to (2,0) node[above left] {$\gamma$};
 \draw[thin,accent] (0,0) to (0,.70);
 \node[accent] at (.30,.31) {$R_0$};
 \fill (0,0) circle (1.2pt);
 \node at (0,-2.14) {(a) A ball at tangency};
 \begin{scope}[shift={(4.95,0)}]
  \foreach \v in {-1.26,-.63,0,.63,1.26}{
    \draw[body,rounded corners=1.1pt] (-1.04,\v-.048) rectangle (1.04,\v+.048);
    \draw[accent,line width=1.3pt] (1.48,\v-.048) to (1.48,\v+.048);
  }
  \draw[flow] (-1.89,.315) to (1.23,.315);
  \draw[flow] (-1.89,-.315) to (1.23,-.315);
  \node[right] at (1.47,.88) {$\Pi K$};
  \node at (0,-2.14) {(b) Parallel obstacles};
 \end{scope}
 \begin{scope}[shift={(9.9,0)}]
  \fill[region] (-.88,-.145) rectangle (.88,.145);
  \foreach \v in {-1,1}{
   \begin{scope}[yscale=\v]
   \draw[body] (-1.05,1.58) to (-1.05,.40) .. controls (-1.05,.16) and (-.99,.145) .. (-.80,.145) to (.80,.145) .. controls (.99,.145) and (1.05,.16) .. (1.05,.40) to (1.05,1.58);
   \end{scope}
  }
  \draw[guide] (-.80,-1.51) to (-.80,1.53);
  \draw[guide] (.80,-1.51) to (.80,1.53);
  \node[below] at (-.80,-1.45) {$a$};
  \node[below] at (.80,-1.45) {$b$};
  \draw[dim] (-.8,.75) to (.8,.75);
  \node at (0,1.03) {$b-a$};
  \node at (0,0) {$U$};
  \node at (1.69,.12) {$D$};
  \draw[flow] (-1.9,0) to (-1.11,0);
  \node at (0,-2.14) {(c) A narrow passage};
 \end{scope}
\end{tikzpicture}
\caption{Sections through a wall in $0\le x_1\le M$. In (a) the ball may touch the wall on both sides. In (b) the transverse projection consists of short intervals. In (c) the small quantity is the volume of $U$ between the two cuts.}
\label{figpass}
\end{figure}

The dependence on the region $D$ specifies which part of the geometry is held fixed as the passage narrows. For $b=M$ it is a half-space or a half-cylinder, and the threshold is uniform over the shapes of the apertures.

\begin{theorem}\label{wallcomplete}
Suppose propagation occurs. If some $a_0\in\R$ satisfies
\begin{equation}\label{wallnormal}
 (x_1-a_0)\nu_1(x)\le0\quad\text{for every }x\in\partial\Omega ,
\end{equation}
then invasion is complete. In particular, this holds if every line parallel to the first axis meets $K$ in the empty set or in a closed interval containing its point at $x_1=a_0$. For each $M>0$ there also exist smooth walls of unbounded transverse extent satisfying \eqref{slab} for which $\ell=1$ in \eqref{rate} and $0<v<1$ throughout $\Om$.
\end{theorem}

We next allow the entrance to face any direction. Let $D,U\subset\Omega$ be disjoint bounded open sets and $V=\Omega\setminus(D\cup U)$ up to null sets. Here $D$ is the chamber and $U$ is its entrance. For a unit vector $e$ and numbers $a<b$ put $\ell_0=b-a$ and assume
\begin{equation}\label{mouth}
 \begin{gathered}
 U\subset\{a<x\cdot e<b\},\qquad
 g(x)=\begin{cases}
 0 &\text{on }D,\\
 (b-x\cdot e)/\ell_0 &\text{on }U,\\
 1 &\text{on }V
 \end{cases}
 \qquad\text{with }g\in H^1_{\rm loc}(\Om).
 \end{gathered}
\end{equation}
The requirement on $g$ holds if the only interfaces inside $\Omega$ are between $U$ and $V$ on $x\cdot e=a$ and between $U$ and $D$ on $x\cdot e=b$. Indeed, in a sufficiently small interior ball at each interface the two affine expressions have the same trace across the plane. Here $H^1_{\rm loc}(\Om)$ means that every smooth compactly supported cutoff times the function belongs to $H^1(\Omega)$.

Let $D$ be the disjoint union up to null sets of finitely many bounded connected Lipschitz domains $D_i$, $1\le i\le m$. Define
\[
 d_*=\min_i|D_i|,\qquad \lambda_i=
 \inf_{\substack{h\in H^1(D_i)\setminus\{0\}\\\int_{D_i}h=0}}
 \frac{\int_{D_i}|\nabla h|^2\,dx}{\int_{D_i} h^2\,dx},
 \qquad \lambda_U=(1+\ell_0^{-2})|U|.
\]
For $0<s\le1/2$ replace $\lambda_U$ by
\[
 \lambda_U=|U|+(|D|+|U|)^{1-2s}(|U|/\ell_0^2)^{2s}.
\]
For every $0<s<1$ fix $0<\delta_*\le\theta$ and choose $\mu,\sigma>0$ such that
\begin{equation}\label{sigmacell}
 -F(r)+\mu(r-\delta_*)^2\ge\sigma\quad\text{for }r\in\R .
\end{equation}
Such a choice is possible since $-F(\delta_*)>0$ and $F\le F(1)$. For $h\in L^1(D_i)$ put $\langle h\rangle_i=|D_i|^{-1}\int_{D_i}h\,dx$. In view of \eqref{mouth}, $g-1\in H^1(\Omega)$. Set
\[
 E_s=\tfrac12\|H^{s/2}(g-1)\|_2^2+\big(F(1)-F(\theta)\big)|U|.
\]

\begin{theorem}\label{chamber}
Assume \eqref{mouth} and $\lambda_i^s\ge 2\mu$ for $1\le i\le m$. There exist $c_*,C>0$, depending only on $f,\delta_*,\mu$, such that either of the conditions
\begin{equation}\label{chsmall}
 \mathrm{(i)}\quad \lambda_U<c_*d_*,\qquad
 \mathrm{(ii)}\quad E_s<\sigma d_*
\end{equation}
implies $0<v<1$ in $\Om$ and $\max_i\langle v\rangle_i<\delta_*$. Moreover,
\[
 \int_D v^2\,dx
 \le\begin{cases}C\lambda_U&\text{under \eqref{chsmall}(i)},\\
                  CE_s&\text{under \eqref{chsmall}(ii)}.
 \end{cases}
\]
For each $d>0$ there exists $C_d$ depending only on $N,s,f,d$ such that
\begin{equation}\label{insideD}
 v(x)\le C_d\left(\int_D v(y)^2\,dy\right)^{2s/(N+4s)}
 \quad\text{whenever } B_d(x)\subset D .
\end{equation}
For $s>1/2$ the integral $\int_D v^2\,dx$ equals $\sup_{t\in\R}\int_D u(t,x)^2\,dx$. These estimates also hold when propagation occurs.
\end{theorem}

By H\"older's inequality for the spectral measure of $g-1$,
\[
 E_s\le \tfrac12(|D|+|U|)^{1-s}
           \big(|U|/\ell_0^2\big)^s+\big(F(1)-F(\theta)\big)|U|.
\]
For fixed geometry, spectral dominated convergence and $\|\nabla g\|_2^2=|U|/\ell_0^2$ give
\[
 \lim_{s\uparrow1}E_s=E_1,\qquad
 E_1=\big(1/(2\ell_0^2)+F(1)-F(\theta)\big)|U| .
\]
Thus the conditions $\lambda_i\ge2\mu$ for all $i$ and $E_1<\sigma d_*$ in \cite[Section 9.2]{Wall} imply the conclusions of Theorem~\ref{chamber} under \eqref{chsmall}(ii) for all $s<1$ sufficiently close to one. Indeed, fix $\sigma'$ strictly between $E_1/d_*$ and $\sigma$. We may decrease $\mu$ slightly to $\mu'>0$ so that \eqref{sigmacell} still holds with $\mu',\sigma'$. This follows by uniform convergence on compact intervals and the bound $F\le F(1)$ outside a fixed interval for $\mu'\ge\mu/2$. Since there are only finitely many cells, $\lambda_i^s\ge2\mu'$ for every $i$ and $E_s<\sigma'd_*$ once $s$ is close enough to one.

The fractional exponent in the incoming problem is essential for the class of all walls. For the next theorem alone take $0<s\le1/2$ with \eqref{bist}. Use the planar wave \eqref{wave} for that exponent. Assume that for some $R_a>0$ the wall satisfies
\begin{equation}\label{solid}
 K\cap\{|y|>R_a\}=[0,M]\times\{y:|y|>R_a\}.
\end{equation}

\begin{theorem}\label{obstruction}
Under \eqref{solid} there exists $\varepsilon_*>0$ depending only on $s,f$ such that every entire solution $U$ with values in $[0,1]$ satisfies
\begin{equation}\label{pastgap}
 \limsup_{t\to-\infty}\ \sup_{x\in\Om}
     |U(t,x)-\phi(x_1-ct)|\ge\varepsilon_* .
\end{equation}
\end{theorem}

By Theorems~\ref{entire} and \ref{obstruction}, under \eqref{bist} the range $1/2<s<1$ is exact for the existence of an incoming solution with prescribed phase for every wall. The proof in Section~\ref{lowsec} uses the interaction of two reflected waves. At time $t<0$ the contribution of the second wave near the first is bounded below by a multiple of $|t|^{-2s}$ per unit time. The integral of this term over the past diverges at and below $s=1/2$.

For each $0<s<1$ the distinction in Corollary~\ref{closedwall} between limits of profiles and the profile of the limiting wall is essential. The limit in the next example has channels that widen gradually. Each approximating wall has an abrupt widening followed by many small obstacles.

\begin{theorem}\label{hauscounter}
For $N=2$ there are $M>0$ and smooth walls $K,K_j$ satisfying \eqref{slab}, all of period two in $y$, such that $K_j\subset K$, $K_j\to K$ in Hausdorff distance, every $K_j$ blocks propagation and propagation occurs for $K$.
\end{theorem}

For the Neumann Laplacian, Matano~\cite[Theorem 6.2 and Corollary 6.3]{Mat} constructed stable nonconstant equilibria in bounded domains joined by a narrow passage. Berestycki, Hamel and Matano~\cite{BHM} studied passage around a compact obstacle. In cylinders of varying cross section, Berestycki, Bouhours and Chapuisat~\cite{BBC} proved that a sudden widening can block a bistable front. Berestycki, Hamel and Matano~\cite{Wall} established the dichotomy and geometric criteria for perforated walls. Their proof of the dichotomy uses the Liouville theorem of Liu, Wang, Wei and Wu \cite{LWWW} for stable solutions of second-order equations. For ignition reactions, Sheng~\cite{ShengB} proved complete invasion for walls with at least $N-2$ independent transverse periods and constructed a wall in dimension three with pointwise but nonuniform decay on the right.

Caffarelli and Stinga~\cite{CS} and Grubb~\cite{Gr} studied regularity for spectral Dirichlet and Neumann powers on bounded domains. For integral dispersal, Brasseur and Coville \cite{BC} and Qiao, Li and Sun \cite{QLS} studied propagation in exterior domains. Coville \cite{Cov} proved a Liouville theorem for the regional fractional Laplacian outside a convex obstacle.

The companion paper on compact obstacles~\cite{CompC} uses the same heat estimates, construction of the incoming solution and comparison on balls. We give these proofs in Sections~\ref{sec:incoming} and \ref{classif} for the full class \eqref{slab}. The geometric arguments in Sections~\ref{sec:pass} and \ref{sec:block} depend on the uniformity in \eqref{rate} and on stationary comparison, respectively.

The minimality property in \cite[Theorem 3]{Wall} underlies the initial-value result of \cite[Corollary 2.2]{Wall}. The half-line equilibrium gives an upper bound for the data, and the least admissible ball radius enters the geometric criteria in \cite[Theorems 6 and 7]{Wall}. Here both objects come from spectral Dirichlet powers. At a point where the ball touches a limiting wall, we compare profiles on the part of the ball where $\psi$ is bounded away from zero. A contraction at zero then gives the comparison on the entire ball. For the chamber in \cite[Section 9]{Wall} the relevant lower bounds are the powers $\lambda_i^s$ in Theorem~\ref{chamber}.

Our proof of Theorem~\ref{stable} uses the nonlocal geometric inequality of Fazly and Sire \cite{FS}. If the gradient directions become aligned on larger and larger balls centred where the solution stays positive, translation gives a stable limit monotone in one direction. A further translation then gives a constant equilibrium. This argument supplies a uniform lower bound for the integral measuring the change of gradient direction. A weighted estimate for the same integral excludes every nonconstant stable limit. For Theorem~\ref{blocking}, the two ends of the domain carry different constant states. We therefore take variations in $L^2$ about a function joining these states and compute its linear contribution by the heat semigroup.

\section{The incoming front}\label{sec:incoming}

In this section $0<s<1$ up to the construction of the incoming solution, where $s>1/2$. Only the inclusion $K\subset\{x_1\ge0\}$, connectedness of $\Omega$ and uniform boundary smoothness are needed in this section. We write $h_+=\max(h,0)$, $h_-=(-h)_+$ and use $C$ for constants that may change between estimates. Superscript $0$ denotes a free semigroup, in the dimension indicated by its input. Norms with no domain specified are taken on the spatial domain in question.

\subsection*{The semigroups}
The Neumann form gives a symmetric heat kernel, positive on the connected domain by the strong maximum principle, with continuous values up to the boundary for positive times by local heat regularity. We use the heat kernel construction in \cite{Ouh}. To justify comparison at infinity, set $\omega(x)=e^{-\sqrt{1+|x|^2}}$. Take smooth cutoffs $0\le\chi_j\le1$ equal to one on $B_j$ and zero off $B_{2j}$ with $|\nabla\chi_j|\le C/j$. For a weak heat subsolution $w$ with nonpositive outward derivative, testing by $\omega^2\chi_j^2 w_+$ gives
\begin{equation}\label{weighted}
 \begin{aligned}
 \tfrac12\frac{d}{dr}\|\omega\chi_jw_+\|_2^2+\|\nabla(\omega\chi_j w_+)\|_2^2
 &\le\|w_+\nabla(\omega\chi_j)\|_2^2\\
 &\le2\|\omega\chi_j w_+\|_2^2+Cj^{-2}\|\omega w_+\|_2^2 .
 \end{aligned}
\end{equation}
Time averaging followed by a limit justifies the test for local energy solutions. For a nonpositive local $L^2$ initial trace and bounded $\|\omega w_+\|_2$ on bounded time intervals, Gronwall's inequality and $j\to\infty$ give $w\le0$. Applying this to both signs of $T_r1-1$ proves conservation. By \eqref{sub} the same conservation and positivity hold for $P_t$.

We record the form and the operator versions of subordination \cite{SSV}. For $c_s=s/\Gamma(1-s)$,
\begin{equation}\label{gen}
 \|H^{s/2}\zeta\|_2^2=c_s\int_0^\infty(\zeta,(I-T_r)\zeta)_{L^2}\,\frac{dr}{r^{1+s}},
 \qquad Ah=c_s\int_0^\infty(h-T_rh)\,\frac{dr}{r^{1+s}} .
\end{equation}
The form identity is spectral calculus for $\zeta\in D(H^{s/2})$. For the second formula take bounded $h$ satisfying $\|T_rh-h\|_\infty=O(r)$ at zero. This includes bounded $C^2$ functions with bounded derivatives and zero normal derivative, by heat comparison with $h\pm r\|\Delta h\|_\infty$. On the space of strong continuity of $T_r$ the additional $O(r)$ bound gives convergence of $(h-P_t h)/t$ in norm to the integral. Indeed the measures
$t^{-1}(1-e^{-r})\mathbb P(S_t\in dr)$ converge weakly to $c_s(1-e^{-r})r^{-1-s}\,dr$. Their Laplace transforms converge to $(1+\lambda)^s-\lambda^s$ for $\lambda\ge0$ by \eqref{sub}. Integrate the bounded quotient $(h-T_rh)/(1-e^{-r})$, approximating it uniformly on compact subintervals of $(0,\infty)$ by continuous piecewise linear functions with values in $L^\infty$. The limiting measure has no atom at zero and the total masses converge, so the two tails can be discarded uniformly as $t\downarrow0$.

For free heat, integration of the Gaussian in \eqref{gen} gives
\begin{equation}\label{kernel}
 A_0h(x)=\frac{C_{N,s}}2\int_{\R^N}
 \frac{2h(x)-h(x+z)-h(x-z)}{|z|^{N+2s}}\,dz,\qquad
 C_{N,s}=\frac{4^s s\Gamma(N/2+s)}{\pi^{N/2}\Gamma(1-s)}
\end{equation}
for bounded $C^2$ functions with bounded derivatives. The $L^1$ gradient norm of the Gaussian is $Cr^{-1/2}$. Integrating $\lambda^{-1/2}\E e^{-\lambda S_t}$ gives $\E S_t^{-1/2}=C_s t^{-1/(2s)}$, whence
\begin{equation}\label{smooth}
 \|\nabla P_t^0h\|_\infty\le Ct^{-1/(2s)}\|h\|_\infty\quad\text{for }t>0 .
\end{equation}

\begin{lemma}\label{remotelemma}
For $B_d(x)\subset\Omega$ and bounded $h$ on $\R^N$,
\begin{equation}\label{remote}
 |P_t(h|_\Omega)(x)-P_t^0h(x)|\le Ct d^{-2s}\|h\|_\infty,\qquad
 P_t\ind_{\Omega\setminus B_d(x)}(x)\le Ct d^{-2s}
 \quad\text{for }t>0 .
\end{equation}
Here $C$ depends only on $N,s$.
\end{lemma}
\begin{proof}
The corresponding ordinary heat functions, taking the difference in the first estimate, are caloric in the ball with zero initial trace. Their absolute values are bounded respectively by $2\|h\|_\infty$ and one. Multiplying these bounds by $(|z-x|^2+2Nr)/d^2$ gives upper barriers at ordinary time $r$ for both signs. One can first compare on balls of slightly smaller radius. At $z=x$ we gain the factor $C\min(1,r/d^2)$. Its average is at most $C(1-e^{-td^{-2s}})$ by $\min(1,b)\le C(1-e^{-b})$ for $b\ge0$ and \eqref{sub}.
\end{proof}

\subsection*{Time comparison}
Put $L=1+\|f'\|_\infty$ and $G(b)=Lb+f(b)$. Picard iteration in \eqref{mild} gives existence and uniqueness from bounded initial data. For $a<t$ in the solution interval, the semigroup identity also gives
\begin{equation}\label{damped}
 u(t,\cdot)=e^{-L(t-a)}P_{t-a}u(a,\cdot)
 +\int_a^t e^{-L(t-r)}P_{t-r}G(u(r,\cdot))\,dr .
\end{equation}
Subsolutions and supersolutions satisfy the corresponding inequalities. Smooth functions in the generator domain satisfying the differential inequalities satisfy these integral ones by time integration. Since $G$ is increasing, the supremum of the positive part of a difference obeys Gronwall's inequality. This yields comparison and invariance of $[0,1]$. With $\mathcal S=\int_0^\infty e^{-Lt}P_t\,dt$, a stationary solution satisfies $w=\mathcal S G(w)$ by sending $a\to-\infty$. Conversely splitting this resolvent integral at any positive time yields \eqref{damped}.

Take $0<\delta<1/6$ and $\kappa>0$ such that
\begin{equation}\label{ends}
 f'\le-4\kappa\quad\text{on }[-3\delta,3\delta]\cup[1-3\delta,1+3\delta].
\end{equation}
Suppose a subsolution $U$ and a supersolution $V$ on $[a,b]$ lie in the same one of these two intervals wherever $U>V$. Then $G(U)-G(V)\le(L-\kappa)(U-V)_+$. Applying \eqref{damped} and Gronwall's inequality after multiplication by $e^{Lt}$ gives
\begin{equation}\label{decayorder}
 \|(U-V)_+(t,\cdot)\|_\infty
 \le e^{-\kappa(t-a)}\|(U-V)_+(a,\cdot)\|_\infty
 \quad\text{for }a\le t\le b .
\end{equation}

\subsection*{Regularity at a reflecting boundary}
At positive elapsed times a solution of \eqref{mild} has a continuous spatial gradient on $\Om$ and satisfies $\partial_\nu u=0$. For $2s>1$ it has continuous second derivatives as well. The constants below may depend on the uniform charts. Write $\|h\|_{C^0}=\|h\|_\infty$ and use the bounded H\"older norms for $0<\beta\le1$, taking the Lipschitz norm for $\beta=1$.

The interior and homogeneous Neumann estimates for heat solutions \cite[Chapter IV]{LSU}, on cylinders of radius comparable to $\min(1,\sqrt r)$ and below the chart radius, give
\begin{equation}\label{heatsecond}
 \|\nabla^j T_rh\|_\infty\le C(1+r^{-(j-\beta)/2})\|h\|_{C^\beta}
 \quad\text{for }r>0,\ j=1,2,\ 0\le\beta\le1 .
\end{equation}
For $\beta=0$ this follows directly by rescaling. To verify the gain for $\beta>0$, use the uniform exterior sphere condition in the form
$(y-x)\cdot\nu(y)\ge-C|y-x|^2$ for $x\in\Om$, $y\in\partial\Omega$. Let $\xi$ be a bounded smooth cutoff of the inward distance agreeing with it in a collar of the boundary and constant away from that collar. Take $\xi=0$ in free space. Then
$B_x(y)=e^{A_1(\|\xi\|_\infty-\xi(y))}|y-x|^2$ satisfies $\partial_\nu B_x\ge0$ and $\Delta B_x\le C_1(1+B_x)$ for suitable $A_1,C_1$. Compare $T_r\min(|\cdot-x|^2,n)$ with $e^{C_1r}(1+B_x)-1$ by \eqref{weighted}. Evaluation at $x$ and monotone convergence give $T_r(|\cdot-x|^2)(x)\le Cr$ for $0<r\le1$. Consequently
$\|T_rh-h\|_\infty\le Cr^{\beta/2}\|h\|_{C^\beta}$. On the cylinder centred at $x$, subtract $h(x)$ and use this bound and the spatial modulus of $h$ in the rescaled estimates. This proves \eqref{heatsecond}.

The same estimates give $\|T_rh\|_{C^\beta}\le C\|h\|_{C^\beta}$ for $0<\beta\le1$. For distances below $\sqrt r$ and the chart radius, integrate the gradient along a path of length comparable to the distance. For larger distances use the approximation just proved or the supremum bound. Interpolating the two spatial moduli and averaging by \eqref{sub} yields
\[
 \|P_t h\|_{C^\gamma}\le Ct^{-(\gamma-\beta)/(2s)}\|h\|_{C^\beta}
 \quad\text{for }0<t\le1,\quad 0\le\beta<\gamma\le1 .
\]
Here $\E S_t^{-p}=C_{p,s}t^{-p/s}$ for $p>0$ follows by integrating the Laplace transform against $\lambda^{p-1}/\Gamma(p)$. Starting at $\beta=0$, apply this estimate to \eqref{mild} on successively shorter time intervals with increments $\gamma-\beta<2s$. Since $f$ is Lipschitz, after finitely many steps we obtain a uniform Lipschitz bound away from the initial time. In the last step \eqref{heatsecond} permits differentiation under the integral, so the gradient is continuous and the normal derivative vanishes. If $2s>1$, take $\beta=1$ and $j=2$ in \eqref{heatsecond}. The singular factor after averaging is $t^{-1/(2s)}$, which is integrable. This proves the assertion on second derivatives.

The equation also holds pointwise in the sense of the generator. Indeed the time derivative in Lemma~\ref{time} below exists on every closed interval separated from the initial time. By \eqref{mild} and continuity of $P_h$ at $h=0$ on bounded Lipschitz functions,
\[
 \lim_{h\downarrow0}\frac{u(t,\cdot)-P_hu(t,\cdot)}h
 = f(u(t,\cdot))-\partial_tu(t,\cdot)
 \quad\text{in the supremum norm at each interior time }t .
\]

\subsection*{The wave on the line}

\begin{lemma}\label{linewave}
Let $0<s<1$ and $c\in\R$. Every continuous profile $\phi$ taking values in $(0,1)$ and satisfying the equation and end conditions in \eqref{wave} in the sense of distributions belongs to $C^{1,\alpha}(\R)$ for $0<\alpha<\min(1,2s)$. The speed is unique and the profile is unique up to translation. Moreover,
\begin{equation}\label{wavebounds}
 \begin{gathered}
 c\int_{\R}|\phi'|^2\,dz=F(1),\qquad
 0<-\phi'(z)\le C(1+|z|)^{-1-2s}\quad\text{for }z\in\R,\\
 \phi(z)+1-\phi(-z)\le Cz^{-2s}\quad\text{for }z\ge1 .
 \end{gathered}
\end{equation}
For $1/2<s<1$ the second derivative is bounded and uniformly continuous, and $|\phi''(z)|\le C(1+|z|)^{-1-2s}$ for $z\in\R$.
\end{lemma}
\begin{proof}
The end limits make $\phi$ uniformly continuous. Mollify the distributional equation in space and apply \eqref{gen} to the smooth translates with the mollified forcing. Uniform convergence yields the free mild formula for $\phi(x-ct)$. Conversely, testing the mild formula against smooth compactly supported functions gives the distributional equation, since the difference quotients of the free semigroup converge on such tests in $L^1$ by \eqref{kernel} and the semigroup identity.

We first compare $\phi(z+b)$ with $\phi(z)$. For large $b>0$ every point where the former is larger has both values in a common interval of \eqref{ends}. Indeed, $\phi$ is close to one on the left, the translate is small on the right, and on each fixed compact interval the translate tends uniformly to zero. By \eqref{decayorder} applied from arbitrarily early times, $\phi(z+b)\le\phi(z)$ for every $z$. Decrease $b$ while retaining the order for all larger shifts. At a positive limiting shift, contact at any point forces equality everywhere by the strictly positive kernel in \eqref{damped}, contrary to the distinct end limits. Strict order on a large compact interval persists for slightly smaller shifts and \eqref{decayorder} again rules out violations in the tails. Thus $\phi$ is nonincreasing.

For $h>0$ put $\rho_h(z)=(\phi(z)-\phi(z+h))/h$. By monotonicity and the end limits, $\|\rho_h\|_1=1$. Write $k_t$ for the free fractional heat kernel on the line. In the mild formula for the difference of the two waves over one unit of time, the reaction difference is at most $\|f'\|_\infty$ times the difference of the values. Iteration and the semigroup law yield
\begin{equation}\label{waveLip}
 0\le\rho_h(z)\le e^{\|f'\|_\infty}(P_1^0\rho_h)(z+c)
 \le e^{\|f'\|_\infty}\|k_1\|_\infty
 \quad\text{for }z\in\R,\ h>0 .
\end{equation}
The last norm is finite by Fourier inversion. This proves a Lipschitz bound independent of $c$. The weak derivative $\rho=-\phi'$ now satisfies
\[
 \rho(z)=(P_1^0\rho)(z+c)
     +\int_0^1(P_t^0(f'(\phi)\rho))(z+ct)\,dt
 \quad\text{for almost every }z\in\R
\]
by distributional differentiation and the chain rule. By \eqref{smooth},
\[
 \|k_t(\cdot+h)-k_t\|_1
 \le C\min(1,|h|t^{-1/(2s)})\le C|h|^\alpha t^{-\alpha/(2s)}
 \quad\text{for }h\in\R,\ t>0 .
\]
Since $\alpha<2s$, the formula gives a uniformly $\alpha$-H\"older continuous representative of $\rho$, with bound depending only on $s,\alpha,\|f'\|_\infty$. The differentiated formula with damping $L$ gives $\rho(z)\ge e^{-L}(P_1^0\rho)(z+c)>0$. For $2s>1$ we can differentiate once more on the kernels, since $\|k_t'\|_1\le Ct^{-1/(2s)}$ is integrable at zero. Uniform continuity follows by truncating the time integral near zero and using continuity of translations in $L^1$.

Choose $\alpha$ also satisfying $1+\alpha>2s$. By the bound $C\min(1,|h|^{1+\alpha})$ on symmetric second differences, \eqref{kernel} holds pointwise by smooth approximation. If $\psi$ is a second profile of speed $d\ge c$, the residual of $\psi(x-ct+b)$ is $(d-c)\psi'\le0$. The corresponding mild inequality follows by mollifying this inequality, as at the start of the proof. Comparison with $\phi$ starts for large $b$, and the infimum of the shifts ordered for all larger shifts is finite by the end limits. At this infimum the same tail argument forces contact. Strict positivity in \eqref{damped} then forces equality of the profiles after translation, whence $d=c$.

For any nonincreasing profile with end values $l_-,l_+$ in $[0,1]$, \eqref{waveLip} and the regularity argument still apply, since $\|\rho_h\|_1=l_{-}-l_{+}\le1$. Integration against $\phi'$ gives
\begin{equation}\label{balance}
 c\int_{\R}|\phi'|^2\,dz=F(l_-)-F(l_+).
\end{equation}
Indeed, for fixed $h>0$ the integral of $\phi'(z)(2\phi(z)-\phi(z+h)-\phi(z-h))$ is zero by integration by parts and translation. Its absolute integral is at most $C\min(1,h^{1+\alpha})\|\phi'\|_1$, which justifies the integration against $h^{-1-2s}\,dh$ by our choice of $\alpha$.

For the end states $1,0$, use the differentiated formula with damping $\kappa$ starting at time $-T$ and let $T\to\infty$. Since $(f'(\phi)+\kappa)\rho\le0$ off some $[-J,J]$, we obtain
\[
 0<\rho(z)\le C\int_0^\infty e^{-\kappa t}
      (P_t^0\ind_{[-J,J]})(z+ct)\,dt\quad\text{for }z\in\R .
\]
For the line kernel we have
\[
 |k_t(x)|+|x|\,|k_t'(x)|\le Ct|x|^{-1-2s}
       \quad\text{for }x\ne0,\ t>0 .
\]
Indeed the corresponding Gaussian expression at ordinary time $r$ is at most $C|x|^{-1}\min(1,r/|x|^2)$. Average as in Lemma~\ref{remotelemma}. For $|z|>4J$ split the time integral at $|z|/(2+2|c|)$. In the first part the kernel arguments have magnitude at least $|z|/4$, and in the second part the exponential factor suffices. This proves the bound on $\rho$ and hence the tail estimates in \eqref{wavebounds}. For $2s>1$, estimate $\rho'$ in the differentiated kernel formula above. In convolutions at $z+ct$ with $0<t\le1$, use the pointwise decay of $\rho(y)$ on $|y|\ge |z|/4$ and the integrable bound on $\|k_t'\|_1$. For $|y|<|z|/4$ and $|z|\ge4|c|+1$, use $\|\rho\|_1=1$ and the pointwise bound on $k_t'$.
\end{proof}

\begin{lemma}\label{waveexist}
Under \eqref{bist} there is a wave \eqref{wave} with positive speed.
\end{lemma}
\begin{proof}
Choose smooth $f_j\to f$ in $C^1([0,1])$ with the same three zeros, signs and positive integral. Approximate $f$ in $C^1$ by polynomials and subtract the quadratic interpolating the errors at the zeros. Sufficiently close approximation preserves the signs by simplicity. In the variables of \cite[Theorem 1.1]{GZ} the profile is $1-2\phi_j$ and the potential is $4\int_{(1-r)/2}^1 f_j(b)\,db$. The potential increases from zero to its maximum at $1-2\theta$ and decreases to a positive value at $1$. Its derivative is positive at interior points where the potential is at most its value at $1$. The cited theorem therefore gives waves for the smooth reactions. Normalise them by $\phi_j(0)=a$ for a fixed $0<a<\theta$.

By \eqref{waveLip}, the derivatives $\phi_j'$ are bounded independently of $c_j,j$ and have a common H\"older modulus by the proof of Lemma~\ref{linewave}. In view of \eqref{balance}, $\|\phi_j'\|_1=1$ and $\int_0^1f>0$, the speeds are bounded away from zero. Let $b_j'=f_j(b_j)$ and $b_j(0)=a$. If $b'=f(b)$, $b(0)=a$, then $a-b_j(1)\to a-b(1)>0$ by continuous dependence and the sign of $f$ on $(0,\theta)$. Use $(\phi_j-a)_+\le\ind_{(-\infty,0)}$ in the damped formula for the wave and $b_j$. Iterating the positive difference and evaluating at time one and position $c_j$ gives
\[
 a\le b_j(1)+e^{L_*}(P_1^0\ind_{(-\infty,0)})(c_j),
 \qquad L_*=\sup_j\|f_j'\|_{L^\infty([0,1])}.
\]
Hence $c_j$ is bounded above. Pass to a subsequence in $C^1_{\rm loc}$, with $c_j\to c>0$, and pass to the limit in the mild formula by bounded convergence. The limit is nonincreasing, and its end values are zeros of $f$ by translation in the mild formula. The right value is zero since $a<\theta$. A left value $\theta$ would contradict \eqref{balance}, because $F(\theta)<0$. Thus the left value is one, and positivity of the kernel gives strict inequalities. Lemma~\ref{linewave} gives strict decrease, and a final translation sets $\phi(0)=\theta$.
\end{proof}

\begin{lemma}\label{time}
For every solution at positive elapsed times the derivative $u_t$ exists continuously in the supremum norm and satisfies the linearised mild equation.
\end{lemma}
\begin{proof}
By \eqref{sub} the Fourier transform of the law of $S_t$ is $e^{-t(i\xi)^s}$, with the principal branch, by passage to the boundary of the right half-plane. For $j=0,1$ put $m_j(t,\xi)=\partial_t^j e^{-t(i\xi)^s}$. Uniformly for $t$ in compact subintervals of $(0,\infty)$, $m_j$ and its first two $\xi$ derivatives decay exponentially in $|\xi|^s$ for $|\xi|\ge1$, and
\[
 |\partial_\xi^k m_j(t,\xi)|\le C|\xi|^{s-k}
 \quad\text{for }0<|\xi|\le1,\quad k=1,2 .
\]
Their inverse transforms are bounded by $C(1+|r|)^{-1-s}$. Indeed for $|r|\ge1$ integrate once by parts, using continuity at zero. The integral of $|\partial_\xi m_j|$ over $|\xi|\le |r|^{-1}$ is $O(|r|^{-s})$. On the complement a second integration by parts bounds the remaining oscillatory integral of $\partial_\xi m_j$ by
\[
 C|r|^{-1}\left(|r|^{1-s}
       +\int_{1/|r|}^1 a^{s-2}\,da+1\right)\le C|r|^{-s}.
\]
The first integration contributes the other factor $|r|^{-1}$. Fourier inversion and dominated convergence now give continuous differentiability of the density in $L^1$. The identity in law $S_t=t^{1/s}S_1$ shows, by scaling the time difference quotients at fixed $t$, that the derivative has $L^1$ norm $C_s/t$. Thus $\|P_t'\|_{\infty\to\infty}\le C_s/t$. We use a preceding time interval of length one below. On a compact interval of positive elapsed times we can instead use any shorter fixed length below the minimum elapsed time.

In \eqref{mild} use the same starting time $t-1$ at $t+h$ and $t$. Integration of $\|P_{r+h}-P_r\|\le C\min(1,h/r)$ shows that $\|u(t+h,\cdot)-u(t,\cdot)\|_\infty\le Ch(1+|\log h|)$ for $0<h<1/2$. Now write $g_r=f(u(r,\cdot))$ and fix $a<t$. Freeze the input at $g_t$ in the time convolution and differentiate that part after changing variables. The remaining integrand in the right difference quotient is bounded near $t$ by $C(1+|\log(t-r)|)$ on $r<t$, and the integral of the unfrozen difference on $[t,t+h]$ is $o(h)$. The right derivative is therefore
\[
 P'_{t-a}u(a,\cdot)+P_{t-a}g_t+
 \int_a^t P'_{t-r}(g_r-g_t)\,dr .
\]
The integrable bound gives continuity of this expression, hence continuous differentiability. Taking difference quotients with both time endpoints shifted in \eqref{mild} proves the equation for $u_t$.
\end{proof}

\subsection*{Uniform control before passage}
In the rest of this section suppose $1/2<s<1$.
\begin{lemma}\label{barriers}
There are $T_*>0$ and lower and upper solutions $w_{-1},w_1$ on $t\le-T_*$ satisfying
\[
 0\le w_1-w_{-1}\le C|t|^{1-2s},\qquad
 |w_\sigma(t,x)-\phi(x_1-ct)|\le C|t|^{1-2s}
 \quad\text{for }x\in\Om,\ \sigma=\pm1 .
\]
Both $T_*$ and $C$ are independent of the wall.
\end{lemma}
\begin{proof}
Take a smooth nonincreasing $\chi$ equal to one on $(-\infty,-1/2]$ and zero on $[-1/4,\infty)$. Write $\chi_R=\chi(x_1/R)$ and $\psi(z)=\phi(z+R-b)$ for $R\ge16$, $|b|\le1$. We first prove
\begin{equation}\label{cut}
 \|A(\chi_R\psi)-\chi_R D_s\psi\|_\infty\le CR^{-2s} .
\end{equation}
Here and below line data are evaluated at $x_1$. At ordinary heat time $r$ the function $\chi_R T_r^0\psi$ has zero normal derivative. The forcing in its heat equation is
$-(\partial_{11}\chi_R)T_r^0\psi-2(\partial_1\chi_R)(T_r^0\psi)'$.
In the strip where $\chi_R$ varies, convolve the line Gaussian with $\psi'$. Within $R/8$ of the evaluation point, $|\psi'|\le CR^{-1-2s}$ by \eqref{wavebounds}. Further away the Gaussian is at most $C/R$ for all $r>0$ and $\|\psi'\|_1=1$. Hence the forcing is bounded by $CR^{-2}$. Comparison gives
$\|T_r(\chi_R\psi)-\chi_R T_r^0\psi\|_\infty\le C\min(1,r/R^2)$, and \eqref{gen} yields \eqref{cut}.

For $t<0$ put $R=-ct$, $e(t)=M_0R^{-2s}$ and
$b(t)=B_0\int_{-\infty}^t e(r)\,dr=B_0M_0R^{1-2s}/(c(2s-1))$. With $z=x_1-ct-\sigma b(t)$ set $p=\chi_R\phi(z)$ and $w_\sigma=p+\sigma e$. Take $t$ so negative that $R\ge16$, $b\le1$ and $e\le\delta$. On the support of the cutoff derivatives we have $z\ge R/2-1$ and $|\partial_t\chi_R|\le C/R$. Thus \eqref{wavebounds} bounds $|\chi_R f(\phi)-f(p)|+|\phi\partial_t\chi_R|$ by $CR^{-2s}$. Applying \eqref{wave} and \eqref{cut}, we get
\[
 \sigma(\partial_t w_\sigma+Aw_\sigma-f(w_\sigma))
 \ge B_0 e\chi_R|\phi'(z)|+e'-CR^{-2s}-e f'(\zeta)
\]
for some $\zeta$ between $p$ and $w_\sigma$. The constant $C$ is independent of $M_0,B_0$. For $p\le\delta$ or $p\ge1-\delta$, use $e'>0$, \eqref{ends} and $M_0>C/\kappa$. For $\delta<p<1-\delta$ the cutoff is one when $R$ is large. Choose $B_0$ with $B_0\min_{\delta\le\phi\le1-\delta}|\phi'|>L+C/M_0$. Finally choose $T_*$ so that all restrictions hold for $t\le-T_*$. The asserted estimates follow from $b(t)=O(R^{1-2s})$ and \eqref{wavebounds}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{entire} and identification of the limit for $s>1/2$]
For every integer $n>T_*$ let $u_n$ solve \eqref{mild} with initial value $(w_{-1}(-n,\cdot))_+$ at time $-n$. By comparison, $u_n$ lies between $\max(0,w_{-1})$ and $\min(1,w_1)$ until time $-T_*$. Since $u_{n+1}(-n,\cdot)\ge u_n(-n,\cdot)$, the sequence increases on its common time intervals. Bounded convergence in \eqref{mild} and Lemma~\ref{barriers} give an entire solution with \eqref{past}. At arbitrarily early times the solution has intermediate values by \eqref{incoming}. Positivity of the kernel and comparison with zero and one give $0<u<1$.

Let $\tilde u$ be a second incoming solution and $h>0$. On each fixed strip $|x_1-ct|\le D$ we have $u(t,x)<\tilde u(t+h,x)$ for sufficiently negative $t$, by the strictly positive minimum of $\phi(z-ch)-\phi(z)$ on $[-D,D]$. Choose $D$ so large that both profiles lie within $\delta/2$ of a common endpoint off this strip. By \eqref{incoming}, \eqref{decayorder} applies to $u$ and $\tilde u(\cdot+h,\cdot)$ up to a sufficiently negative time. Sending $a\to-\infty$ and propagating the order gives $u(t,x)\le\tilde u(t+h,x)$ for every $t,x$. Sending $h\downarrow0$ and exchanging the solutions proves uniqueness.

Taking $\tilde u=u$ gives $u_t\ge0$ by Lemma~\ref{time}. Strict order on the strip gives arbitrarily early times $r$ with $u_t(r,\cdot)$ positive somewhere by the mean value theorem. Since $G'\ge0$, the linearised formula yields $u_t(t,\cdot)\ge e^{-L(t-r)}P_{t-r}u_t(r,\cdot)>0$ for $t>r$. Thus $u$ has a pointwise limit $v_+$, and the limit solves the stationary equation by bounded convergence in \eqref{mild}. It is continuous by heat regularisation, so Dini's theorem gives local uniform convergence. The inequalities $v_+\ge u(a,\cdot)$ for all $a$ and \eqref{incoming} give \eqref{left}.

For a stationary $w$ satisfying \eqref{left}, choose $d$ such that $w\ge1-\delta$ on $x_1<-d$. On $x_1\ge-d$ we have $u\le\delta$ throughout the remote past by \eqref{incoming}. Wherever $u>w$ the two values then lie in a common interval of \eqref{ends}. A second application of \eqref{decayorder} from $a\to-\infty$, followed by comparison, gives $u\le w$ for all time. Since $v_+\in\mathcal V$ and $v_+\le w$ for every $w\in\mathcal V$, we have $v_+=v$.
\end{proof}

\section{Stable solutions and the two limits}\label{classif}

Throughout this section $0<s<1$. For a domain $\Omega$ as in \eqref{slab} let
$\mathcal E_\Omega(\zeta)=\|H^{s/2}\zeta\|_2^2$. Stability on $\Omega$ means
\begin{equation}\label{stabo}
 \int_\Omega f'(w)\zeta^2\,dx\le\mathcal E_\Omega(\zeta)
 \quad\text{for }\zeta=\zeta_0|_\Omega,\quad
 \zeta_0\in C_c^\infty(\R^N) .
\end{equation}
The tests may meet the boundary. This is useful when the obstacle varies.

We first need a comparison function whose height exceeds $\theta$. Its radius can be chosen before the domain is specified.

\begin{lemma}\label{ball}
The infimum in \eqref{leastR} is attained and positive. Each corresponding $\psi$ is radial, strictly decreasing in the radius, continuous after zero extension and has $\theta<m<\psi(y_0)<1$ for some $y_0\in B_{R_0}$ and $m$. For $\dist(z,K)\ge R_0$, the translate $\psi_z$ is a stationary mild subsolution. If a positive stationary solution $w$ dominates $\psi_z$ at one such centre, then
\[
 w\ge\psi_b,\qquad w(b+y_0)\ge m
\]
for every $b$ in the same connected component of $\{b\in\R^N:\dist(b,K)\ge R_0\}$. For $K=\varnothing$ the set of centres is $\R^N$.
\end{lemma}
\begin{proof}
For a sufficiently large $R$ minimise
\[
 \tfrac12\|J_R^{s/2}h\|_2^2-\int_{B_R}F(h)\,dx
 \quad\text{over }h\in D(J_R^{s/2}).
\]
The first eigenvalue is positive, $F$ is bounded above and the form domain embeds compactly in $L^2(B_R)$ by eigenfunction expansion. Since $f$ is Lipschitz and $f(0)=0$, the potential integral is continuous under strong $L^2$ convergence. Hence a minimiser exists. If $h_* = \min(1,\max(0,h))$, then $F(h_*)\ge F(h)$ and $\|J_R^{s/2}h_*\|_2\le\|J_R^{s/2}h\|_2$. For the latter fact use \eqref{gen} with Dirichlet heat. At each heat time the form of $I-e^{-rJ_R}$ is half the integral of squared differences against the heat kernel plus the integral of $h^2(1-e^{-rJ_R}1)$. Both terms decrease under truncation.

Choose a smooth $0\le\zeta\le1$ compactly supported in $B_1$, equal to one on a sufficiently large concentric ball that $\int_{B_1}F(\zeta)>0$. The two terms at $\zeta(\cdot/R)$ scale as $R^{N-2s}$ and $R^N$, respectively. Hence the minimum is negative for all large $R$, so that a truncated minimiser is nonzero. The first variation gives $J_R^s h=f(h)$ and
\[
 h=(L+J_R^s)^{-1}G(h)\quad\text{in }B_R .
\]
For every nonzero solution in $[0,1]$, positivity and bounded convergence in this subordinated Dirichlet resolvent give a positive continuous representative tending to zero at the boundary. Its maximum is less than one since $G(h)\le L$ and the Dirichlet heat evolution of one is strictly below one at positive times. Testing by $h$ and using the first eigenvalue $\lambda_1$ of $J_1$ gives
\[
 0<R^{-2s}\lambda_1^s\|h\|_2^2\le \int_{B_R}h f(h)\,dx\le L\|h\|_2^2 .
\]
In particular, $\max h>\theta$ and $0<R_0<\infty$.

Take $R_j\in\mathcal R$ tending to $R_0$. Rescaling the solutions to $B_1$ gives
\[
 h_j=(I+J_1^s)^{-1}\big(h_j+R_j^{2s} f(h_j)\big).
\]
This resolvent maps bounded sets of $L^\infty$ into relatively compact sets of $C(\overline B_1)$. Indeed it averages ordinary Dirichlet heat operators against a finite measure on $(0,\infty)$ by \eqref{sub}. The portion of ordinary times below $\varepsilon$ tends to zero in operator norm. The rest factors through the compact heat operator at time $\varepsilon/2$, by heat regularisation up to the boundary. Thus a subsequence converges uniformly, and its limit has maximum at least $\theta$. The resolvent equation passes to the limit. Rescaling back yields a nonzero solution at $R_0$, to which the preceding strict inequalities apply. Take any such $\psi$ and choose $m,y_0$ as stated.

To verify the symmetry, fix a unit vector $e$ and $0<d<R_0$. For $x$ in the cap $C_d=B_{R_0}\cap\{x\cdot e>d\}$ let $x^d=x-2(x\cdot e-d)e$. Put $p_d(x)=\psi(x)-\psi(x^d)$ and $E_d=\{x\in C_d:p_d(x)>0\}$. For ordinary Dirichlet heat on the ball from $G(\psi)$, the difference of the values at $x,x^d$ is caloric in the cap, zero on the plane, and nonpositive on the spherical boundary. Dominate it by killed heat on the cap from the positive part of the initial difference. Subordination, the resolvent representation and free heat domination give
\[
 \|(p_d)_+\|_\infty\le
 \Lip(G)\|(p_d)_+\|_\infty
 \int_0^\infty e^{-Lt}\min\{1,Ct^{-N/(2s)}|E_d|\}\,dt .
\]
Here the free density is bounded by $Ct^{-N/(2s)}$ by Fourier inversion. The integral tends to zero with $|E_d|$, so $p_d\le0$ for $d$ near $R_0$. Whenever this order holds with $d>0$, the heat difference is strictly negative inside the cap at positive times by the strong maximum principle, since the reflected spherical boundary lies inside the ball away from the plane. Hence $p_d<0$. At any positive limiting position as $d$ decreases, this strict order persists on a compact subset omitting arbitrarily small measure of the cap. The new caps differ in arbitrarily small measure as well, so the displayed inequality continues the order. Thus it holds down to $d=0$. Applying the argument for $-e$ gives symmetry across every central plane. Strict comparison for $d>0$ proves strict radial decrease.

Extend $\psi$ by zero. Ordinary heat comparison on the ball gives domination of the killed heat evolution there by $T_r$ on nonnegative inputs, after translation. This remains valid at tangency since the open ball lies in $\Omega$ and the Neumann heat solution is nonnegative on the sphere. By \eqref{sub} this carries over to $P_t$. Splitting the Dirichlet resolvent integral at $t$ therefore gives the subsolution inequality in \eqref{damped} on the whole domain. If $w\ge\psi_z$, the resolvent formulas also give
\[
 w-\psi_z\ge\mathcal S(\ind_{\Omega\setminus B_{R_0}(z)}G(w))
 \quad\text{on }\overline B_{R_0}(z).
\]
The right side is continuous and strictly positive there. Its positive minimum and uniform continuity of $w$ on compact sets show that the admissible centres form a relatively open set. Continuity makes this set relatively closed as well. The assertion follows by connectedness.
\end{proof}

\subsection*{The least stationary solution}
For a profile $\psi$ from Lemma~\ref{ball} put
\begin{equation}\label{seedall}
 h_0(x)=\sup_{z\in\R^N,\ z_1\le-R_0}\psi_z(x),
 \qquad V(t,x)=U(t,x;h_0)
 \quad\text{for }x\in\Om,\ t\ge0 .
\end{equation}
Every ball used here is contained in $\{x_1<0\}$. Thus $h_0$ vanishes on $\{x_1\ge0\}$, equals $\max\psi$ on $\{x_1\le-R_0\}$ and depends only on $x_1$. The common modulus of continuity of the translates is also a modulus of continuity of $h_0$.

\begin{lemma}\label{leastall}
For every $0<s<1$, $v\in\mathcal V$ and $0<v\le1$ on $\Om$. We have $V(t,\cdot)\uparrow v$ locally uniformly on $\Om$ as $t\to\infty$ and $V(t,x)<v(x)$ for $t>0$, $x\in\Om$.
\end{lemma}
\begin{proof}
Each $w\in\mathcal V$ is strictly positive by \eqref{left} and the resolvent formula. It dominates $\psi_z$ for $z_1$ sufficiently negative. Lemma~\ref{ball} and connectedness of the half-space of centres give $w\ge h_0$. To see that $h_0$ is a subsolution, replace the translates on the right of their inequalities in \eqref{damped} by $h_0$ and take the supremum on the left. Thus $V(t)\ge h_0$ and comparison with its own time translates gives monotonicity. Also $V(t)\le w$ for every $w\in\mathcal V$.

By bounded convergence in \eqref{mild} the limit $W$ of $V(t)$ is stationary. It is continuous up to the boundary by heat regularisation, and the convergence is locally uniform by Dini's theorem. Put $a=\lim_{r\to\infty}\inf_{x_1<-r}W(x)$. Since $a\ge\max\psi>\theta$, for $0<\epsilon<a$ we have $W\ge a-\epsilon$ to the left of some plane. For each fixed $t>0$ the mass assigned to the other side by $P_t$ tends to zero uniformly as $x_1\to-\infty$, by Lemma~\ref{remotelemma}. From $W=\mathcal S G(W)$ and bounded convergence of the mass integrals we get $a\ge G(a-\epsilon)/L$. Letting $\epsilon\downarrow0$ yields $f(a)\le0$ and thus $a=1$. Hence $W\in\mathcal V$, so $W=v$. Since $h_0$ has left limit $\max\psi<1$, the inequality
\[
 v-V(t,\cdot)\ge e^{-Lt}P_t(v-h_0)>0\quad\text{for }t>0
\]
follows by \eqref{damped} and kernel positivity.
\end{proof}

\begin{lemma}\label{stability}
The least stationary solution $v$ in \eqref{v} is stable on $\Omega$.
\end{lemma}
\begin{proof}
Fix $t>0$ and write $p=v-V(t,\cdot)>0$. The kernel $P_h(x,dy)$ is symmetric with respect to Lebesgue measure. For $h>0$,
\[
 (\zeta,(I-P_h)\zeta)_{L^2}
 \ge\int_\Omega\frac{\zeta^2}{p}(p-P_h p)\,dx .
\]
Indeed, by symmetry, the difference between the two sides is
\[
 \frac12\int_{\Omega}\int_{\Omega}p(x)p(y)
 \left(\frac{\zeta(x)}{p(x)}-\frac{\zeta(y)}{p(y)}\right)^2
 P_h(x,dy)\,dx .
\]
The function $p$ has a positive lower bound on the compact support of $\zeta$ in $\Om$. Since $v-V(t+h,\cdot)\le p$, \eqref{mild} gives
\[
 p-P_hp\ge\int_0^h P_{h-r}\big(f(v)-f(V(t+r,\cdot))\big)\,dr .
\]
Divide the preceding inequalities by $h$ and let $h\downarrow0$. Spectral calculus on the left and the heat initial trace and Lemma~\ref{time} on the right yield
\[
 \mathcal E_\Omega(\zeta)\ge
 \int_\Omega\zeta^2\,\frac{f(v)-f(V(t,\cdot))}{v-V(t,\cdot)}\,dx .
\]
The quotient is bounded by $L$ in absolute value. Bounded convergence as $t\to\infty$ gives \eqref{stabo}.
\end{proof}

\begin{lemma}\label{compact}
Let $\Omega_j$ be domains of the stated smoothness containing $B_{r_j}$, where $r_j\to\infty$. Let $w_j$ be stationary solutions in $[0,1]$. A subsequence converges locally uniformly to a stationary solution on $\R^N$. Stability passes to this limit.
\end{lemma}
\begin{proof}
Write $P_t^j$ for the semigroup in $\Omega_j$ and extend $w_j$ by zero. By Lemma~\ref{remotelemma} and \eqref{mild}, on a fixed compact set $w_j$ differs by $O(r_j^{-2s})$ from
\begin{equation}\label{freeexpr}
 P_1^0w_j+\int_0^1P_t^0 f(w_j)\,dt .
\end{equation}
The expressions in \eqref{freeexpr} are equicontinuous for every $s>0$. Indeed the integral over $0<t<\epsilon$ is bounded in absolute value by $\epsilon\|f\|_{L^\infty([0,1])}$, and the remaining terms have a Lipschitz bound depending on $\epsilon$ by \eqref{smooth}. Compactness follows by exhaustion, and \eqref{remote} and bounded convergence in \eqref{mild} give stationarity on each finite time interval. For fixed $\zeta\in C_c^\infty(\R^N)$, \eqref{remote} gives
\[
 h^{-1}|(\zeta,(P_h^j-P_h^0)\zeta)|\le C_\zeta r_j^{-2s}
 \quad\text{for }h>0\text{ and large }j .
\]
Let $h\downarrow0$ and then $j\to\infty$ in the comparison of quadratic forms. The potential integrals converge by local uniform convergence, proving \eqref{stab0}.
\end{proof}

\begin{lemma}\label{sup}
Every nonconstant stationary solution $w:\R^N\to[0,1]$ satisfies $\sup_{\R^N}w<1$.
\end{lemma}
\begin{proof}
If $\sup w=1$, translate points where $w$ approaches one to the origin. By Lemma~\ref{compact} a limit attains one. Its resolvent formula and strict positivity of the kernel force it to equal one everywhere. Hence $w$ dominates some translate of $\psi$ in Lemma~\ref{ball}. Moving the centre over $\R^N$ gives $a=\inf w\ge m>\theta$. Since $w=\mathcal S G(w)\ge G(a)/L$, we have $f(a)\le0$ and $a=1$ by \eqref{bist}. This contradicts the choice of $w$.
\end{proof}

\subsection*{An estimate for the gradient}
Let $w$ be a stationary solution on $\R^N$. The proof of \eqref{heatsecond} gives a global Lipschitz bound depending only on $N,s,f$. In the mild equation on the preceding unit interval, differentiate in space on the inputs. The forcing becomes $f'(w)\nabla w$, which is bounded. The increment estimate after \eqref{heatsecond} now gives a uniform bound for $\|w\|_{C^{1,\alpha}(\R^N)}$ whenever $s<\alpha<\min(1,2s)$. Fix such an $\alpha$ and assume henceforth that $w$ is stable. Put
\[
 \begin{gathered}
 b(x)=\nabla w(x),\qquad a(x)=|b(x)|\quad\text{for }x\in\R^N,\\
 J(x,y)=a(x)a(y)-b(x)\cdot b(y),\qquad
 k(x,y)=C_{N,s}|x-y|^{-N-2s}\quad\text{for }x\ne y .
 \end{gathered}
\]
For $\eta:\R^N\to\R$ define
$\Gamma_s(\eta)(x)=\int_{\R^N}(\eta(x)-\eta(y))^2 k(x,y)\,dy$.

\begin{lemma}\label{alignment}
For nonnegative $\eta\in C_c^\infty(\R^N)$ one has
\begin{equation}\label{geoineq}
 \iint\limits_{\R^N\times\R^N} J(x,y)\eta(x)\eta(y) k(x,y)\,dx\,dy
 \le\tfrac12\int_{\R^N}a(x)^2\Gamma_s(\eta)(x)\,dx .
\end{equation}
\end{lemma}
\begin{proof}
We give the calculation behind the geometric inequality in \cite{FS}. Testing the stationary mild equation at time $h$ against a smooth test, dividing by $h$ and letting $h\downarrow0$ gives $A_0w=f(w)$ in distributions. Here the free difference quotients converge on the test in $L^1$ by \eqref{kernel} and the semigroup identity. Differentiation gives $A_0b_i=f'(w)b_i$ for $1\le i\le N$. Test these equations by $b_i\eta^2$, sum and subtract the equality from \eqref{stab0} tested by $a\eta$. The tests are compactly supported $\alpha$-H\"older functions. Since $\alpha>s$, the squared differences in their $H^s$ seminorms are integrable at the diagonal. The tests are therefore admissible by smooth approximation in $H^s$. For the differentiated equation one may first localise $b_i$ on a larger ball, since the kernel is integrable off that ball for points of the support. The difference of the quadratic expressions gives
\[
 \iint\limits_{\R^N\times\R^N} J(x,y)\eta(x)\eta(y)k(x,y)\,dx\,dy
 \le\tfrac12\iint\limits_{\R^N\times\R^N} b(x)\cdot b(y)(\eta(x)-\eta(y))^2 k(x,y)\,dx\,dy .
\]
Using $2b(x)\cdot b(y)\le a(x)^2+a(y)^2$ and symmetry proves \eqref{geoineq}.
\end{proof}

For $R\ge1$ let
\[
 \omega_R(x)=(1+|x|^2/R^2)^{-(N+2s)/2},\qquad \eta_R=\sqrt{\omega_R}.
\]
Then
\begin{equation}\label{weight}
 |A_0\omega_R|+\Gamma_s(\eta_R)\le CR^{-2s}\omega_R
 \quad\text{on }\R^N .
\end{equation}
It suffices to take $R=1$. Set $r=(1+|x|)/2$. On $B_r(x)$,
$|D^2\omega_1|+|\nabla\eta_1|^2\le C r^{-2}\omega_1(x)$. Use the second difference in \eqref{kernel} and the first difference of $\eta_1$. On the complement the terms at $x$ cost at most $Cr^{-2s}\omega_1(x)$, and the terms at $y$ at most $Cr^{-N-2s}\int_{\R^N}\omega_1$. This proves \eqref{weight}. 

We also need
\begin{equation}\label{gradw}
 \int_{\R^N}|\nabla w|^2\omega_R\,dx
 \le C\int_{\R^N} w\omega_R\,dx\quad\text{for }R\ge1 .
\end{equation}
Write $p_t$ for the free kernel in $\R^N$. As in Lemma~\ref{linewave}, the Gaussian estimate and subordination give
\[
 p_t(x)+|x||\nabla p_t(x)|\le Ct|x|^{-N-2s}
 \quad\text{for }x\ne0,\ t>0 .
\]
We deduce the bounds
\[
 p_t*\omega_R\le C\omega_R,\qquad
 |\nabla p_t|*\omega_R\le Ct^{-1/(2s)}\omega_R
 \quad\text{for }0<t\le1,\quad R\ge1 .
\]
Indeed on $|x|\le2R$ these follow from the $L^1$ bounds on the kernels, since $\omega_R$ there is bounded below. For $|x|>2R$ and $|x-y|\le|x|/2$ use $\omega_R(y)\le C\omega_R(x)$ and the same $L^1$ bounds. On the complement use the pointwise kernel estimates and $\int_{\R^N}\omega_R\,dx=C R^N$, which give $Ct|x|^{-N-2s}R^N\le C\omega_R(x)$ for both terms.

In the stationary formula over time $t$, differentiate the initial heat term on the kernel and the integral on its input. Thus
\[
 |\nabla w|\le|\nabla p_t|*w+
    L\int_0^t p_r*|\nabla w|\,dr \quad\text{for }0<t\le1 .
\]
Multiply by $\omega_R$ and integrate. The second term is bounded by $CLt\int_{\R^N}|\nabla w|\omega_R\,dx$, by the preceding estimates. Fix $t>0$ so small that $CLt<1/2$. Absorbing this term gives $\int_{\R^N}|\nabla w|\omega_R\,dx\le C\int_{\R^N}w\omega_R\,dx$. Boundedness of the gradient proves \eqref{gradw}.

Approximating $\eta_R$ in $H^s$ by nonnegative smooth cutoffs, we extend the estimate of Lemma~\ref{alignment} to $\eta_R$ by Fatou's lemma on the left and boundedness of $a$ on the right. Hence \eqref{gradw} and \eqref{weight} give
\begin{equation}\label{upper}
 \iint\limits_{\R^N\times\R^N} J(x,y)\eta_R(x)\eta_R(y) k(x,y)\,dx\,dy
 \le CR^{-2s}\int_{\R^N} w\omega_R\,dx .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{stable}]
A constant solution with value $\theta$ is unstable. Indeed the test $\zeta(\cdot/R)$ in \eqref{stab0} would give a positive term of order $R^N$ bounded by a term of order $R^{N-2s}$ for any fixed nonzero test. Suppose, therefore, that $w$ is nonconstant. By positivity and Lemma~\ref{sup}, $0<w\le m_*<1$ for $m_*=\sup w$.

Choose $0<d_0<\theta$ and $\kappa_0>0$ so that $f(r)\le-\kappa_0 r$ on $[0,d_0]$. We claim that some $r_0,c_0>0$ satisfy
\begin{equation}\label{lower}
 \iint\limits_{B_{r_0}(z)\times B_{r_0}(z)} J(x,y)k(x,y)\,dx\,dy
 \ge c_0\quad\text{whenever }w(z)\ge d_0 .
\end{equation}
Otherwise there are $z_j$ with $w(z_j)\ge d_0$ for which the integral with radius $j$ is below $1/j$. By Lemma~\ref{compact} and the uniform $C^{1,\alpha}$ bound, a subsequence of $w(z_j+\cdot)$ converges in $C^1_{\rm loc}$ to a stable solution $W$ with $W(0)\ge d_0$ and $W\le m_*$. By Fatou's lemma the corresponding $J$ vanishes off the diagonal, first almost everywhere and then everywhere by continuity. A constant $W$ would equal $\theta$. Otherwise, fix a unit vector $e$ along a nonzero gradient of $W$. Equality in Cauchy-Schwarz shows that every gradient is a nonnegative multiple of $e$. Integration on affine hyperplanes gives $W(x)=q(x\cdot e)$ with $q$ nondecreasing. Translating by $je$ now gives a stable constant limit $q(+\infty)\in[d_0,m_*]$ by Lemma~\ref{compact}. This again forces the unstable value $\theta$, proving \eqref{lower}.

For $R\ge\max(1,r_0)$, multiply \eqref{lower} by $\omega_R(z)$ and integrate on $\{w\ge d_0\}$. When $x,y\in B_{r_0}(z)$ we have $\omega_R(z)\le C\eta_R(x)\eta_R(y)$, and for fixed $x,y$ such $z$ occupy volume at most $|B_{r_0}|$. Tonelli's theorem and \eqref{upper} give
\[
 \int_{\{w\ge d_0\}}\omega_R\,dx\le CR^{-2s}\int_{\R^N} w\omega_R\,dx .
\]
On the other hand $f(w)\le-\kappa_0 w+C\ind_{\{w\ge d_0\}}$. Testing against $\omega_R$ and using \eqref{weight} yields
\[
 \kappa_0\int_{\R^N}w\omega_R\,dx
 \le C\int_{\{w\ge d_0\}}\omega_R\,dx+CR^{-2s}\int_{\R^N}w\omega_R\,dx .
\]
Here $\int_{\R^N} f(w)\omega_R\,dx=\int_{\R^N} w A_0\omega_R\,dx$ follows by truncating \eqref{kernel} symmetrically and passing to the limit, using the second difference bound $C\min(1,|h|^{1+\alpha})$ for $w$ at increment $h$ with $1+\alpha>2s$ and $\omega_R\in W^{2,1}(\R^N)$. Combining the last two bounds gives $\kappa_0\le CR^{-2s}$ for arbitrarily large $R$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dichotomy}]
For each $0<\epsilon<1/2$ there exists $D_\epsilon$ depending only on $N,s,f,\epsilon$ such that
\begin{equation}\label{pure}
 \min(v(x),1-v(x))<\epsilon\quad\text{if }\dist(x,K)>D_\epsilon .
\end{equation}
Otherwise a sequence of translated examples would give, by Lemmas~\ref{stability} and \ref{compact}, a stable free solution with value in $[\epsilon,1-\epsilon]$ at the origin. This contradicts Theorem~\ref{stable}. The half-spaces $x_1>M+D_\epsilon$ and $x_1<-D_\epsilon$ are connected. Continuity, \eqref{left} and the overlap of each half-space with the corresponding ones for smaller $\epsilon$ give the uniform limits $1$ on the left and $\ell\in\{0,1\}$ on the right.

We prove the rate on the right. Write $p=|v-\ell|$ and set $g_0(r)=f(r)$, $g_1(r)=-f(1-r)$. By \eqref{ends} and \eqref{pure} there is a uniform $D_*>0$ such that
\[
 g_\ell(p)+\kappa p\le C\ind_{\{x_1\le M+D_*\}}\quad\text{on }\Omega .
\]
Using the stationary formula for $p$ with damping $\kappa$ over one unit of time gives
\[
 p\le e^{-\kappa}P_1p+
 C\int_0^1 P_r\ind_{\{x_1\le M+D_*\}}\,dr .
\]
Set $H_*(d)=\sup_{x_1\ge M+D_*+d}p(x)$ for $d>0$. Given $0<\sigma<1$, apply Lemma~\ref{remotelemma} outside $B_{\sigma d}(x)$ and bound $p$ inside by $H_*((1-\sigma)d)$. We obtain
\[
 H_*(d)\le e^{-\kappa}H_*((1-\sigma)d)+C_\sigma d^{-2s}.
\]
Choose $\sigma$ small enough that $e^{-\kappa}(1-\sigma)^{-2s}<1$. Iteration and $H_*\le1$ give $H_*(d)\le C d^{-2s}$. The same proof for $1-v$ in the left half-space gives \eqref{rate} after increasing $C$ on bounded depth intervals.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{closedwall}]
Let $Q\subset\Omega$ be compact. It has positive distance from $K_j$ for all large $j$, bounded below by some $d>0$. By \eqref{remote} and the mild formula, $v_j$ differs on $Q$ from $P_h^0\tilde v_j$ by at most $Ch(1+d^{-2s})$ for $0<h\le1$, with a tilde denoting zero extension. At fixed $h$ the approximations are equicontinuous by \eqref{smooth}. Letting $h\downarrow0$ and using a compact exhaustion gives the required compactness. The uniform estimate \eqref{rate} passes to each limit $W$ pointwise with the same constant, hence uniformly in the transverse variable.

For the last assertion we show that $W$ is stationary. Regard the resolvents $(I+H_j)^{-1}$ on $\Omega_j=\R^N\setminus K_j$ as operators on $L^2(\R^N)$ by restriction and zero extension of the output. They converge strongly to the similarly extended $(I+H)^{-1}$. Indeed for $b\in L^2(\R^N)$ let $h_j=(I+H_j)^{-1}b$. The zero extensions of $h_j$ and of $\nabla h_j$ are bounded in $L^2$ by the energy identity. Every weak limit of this pair vanishes on $K$ by the local volume assumption, first testing on bounded subsets of $K$. On each compact subset of $\Omega$, distributional differentiation identifies the second component with the gradient of the first. Testing with the restrictions of $\zeta\in C_c^\infty(\R^N)$ gives
\[
 \int_\Omega(h\zeta+\nabla h\cdot\nabla\zeta)\,dx=\int_\Omega b\zeta\,dx .
\]
Such restrictions are dense in $H^1(\Omega)$ by extension and approximation. Thus $h=(I+H)^{-1}b$. The squared norms of the pairs equal $\int_{\R^N} b\tilde h_j\,dx$, which converges to the squared norm of the limiting pair. This proves strong convergence.

Approximate $e^{-r\lambda}$ uniformly for $\lambda\ge0$ by polynomials in $(1+\lambda)^{-1}$ with zero constant term. We deduce strong convergence of the extended ordinary heat operators for each $r>0$. For uniformly bounded inputs converging locally in $L^2$ after zero extension, first truncate them to $B_R$. On any fixed compact set the discarded parts cost at most $C_Q e^{Cr}\|\omega\ind_{\R^N\setminus B_R}\|_2$ in $L^2$, by the weighted heat calculation in \eqref{weighted} for both signs. Let $R\to\infty$ before averaging, using the uniform supremum bound for dominated convergence in \eqref{sub}. This gives local $L^2$ convergence of the fractional evolutions. The local volume assumption, compact convergence in $\Omega$ and boundedness give precisely this input convergence for $\tilde v_j$ and $f(\tilde v_j)$. Pass to the limit in the stationary mild formula. Since $W$ satisfies \eqref{left}, minimality yields $v\le W$. The right tail of $W$ proves blocking.
\end{proof}

\begin{lemma}\label{halfprofile}
Problem \eqref{half} has a unique solution. It is strictly increasing on $(0,\infty)$ and $H_s(-x_1)\le v(x)$ on $\Om$.
\end{lemma}
\begin{proof}
Let $O=\{x_1<0\}$, $d=-x_1$, and let $\psi$ be as in Lemma~\ref{ball}. On $O$ put
\[
 h_0(x)=\sup_{z_1\le-R_0}\psi_z(x) ,
\]
where the other coordinates of $z$ vary freely. By translation this is a function of $d$ alone, nondecreasing in $d$ since the admissible first arguments of $\psi$ are $[R_0-d,\infty)$. It vanishes at zero and equals $\max\psi$ for $d\ge2R_0$. By \eqref{left} and Lemma~\ref{ball} it is bounded by $v$. Each translate is a mild subsolution for $J_O^s$ by Dirichlet heat comparison. Replacing the inputs on the right by $h_0$ and taking the supremum on the left gives the subsolution inequality for $h_0$.

The Dirichlet evolution from $h_0$ increases in time. It stays below one and below $v$ by comparison, since the Neumann heat evolution on $\Omega$ dominates the killed evolution on $O$ for nonnegative inputs. In \eqref{damped} both inputs are nonnegative, and the corresponding assertion for the damped semigroups follows by subordination. Planar inputs evolve by the half-line semigroup. The ordinary heat formula there is line heat applied to the odd extension. It preserves nonnegative nondecreasing data on the half-line. Picard iteration in \eqref{damped} therefore preserves this order. Bounded convergence yields a nondecreasing stationary limit $H_s$ vanishing continuously at zero by the Dirichlet resolvent representation. Since $G(H_s)$ has a nonconstant nondecreasing odd extension, convolution with each positive Gaussian is strictly increasing. The resolvent formula gives strict increase for $H_s$. At $+\infty$ it gives $b=G(b)/L$ by translation and dominated convergence, where $b=H_s(+\infty)\ge\max\psi>\theta$. Thus $b=1$.

For two positive solutions $H_1,H_2$ of \eqref{half} let $h_\lambda(d)=H_2(d-\lambda)$ for $\lambda\ge0$, using zero extension. It is a subsolution by inclusion of half-lines. For large $\lambda$, any violation of $h_\lambda\le H_1$ occurs where both values are in $[1-\delta,1]$. The resolvent inequality then gives
\[
 \|(h_\lambda-H_1)_+\|_\infty\le (1-\kappa/L)\|(h_\lambda-H_1)_+\|_\infty .
\]
At a positive infimum $\lambda_*$ of shifts ordered for all larger shifts, continuity gives order, and the positive resolvent kernel gives strict inequality on $(0,\infty)$ from the gap on $(0,\lambda_*)$. The order persists for slightly smaller shifts on $[\lambda_*/2,D]$ for large fixed $D$ and holds trivially below this interval. The same contraction handles $d>D$. Thus $\lambda_*=0$, and reversing the roles gives equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{data}]
Lemmas~\ref{ball} and \ref{halfprofile} prove the assertions on $R_0,\psi$ and $H_s$. If $\psi_z\le u_0\le H_s(-x_1)$ and $-R_0<z_1<0$, continuity on the left and positivity of $\psi_z$ at $(0,z_2,\ldots,z_N)$ contradict $H_s(0)=0$. Thus it suffices to take $z_1\le-R_0$. For such a centre, $U(t,\cdot;\psi_z)$ increases by comparison and is bounded above by $v$. Its limit $w$ is stationary by bounded convergence, strictly positive by the kernel formula, and satisfies $w\ge\psi_z$. Lemma~\ref{ball} gives $w\ge h_0$ by moving the centre in $\{z_1\le-R_0\}$. Therefore $w\ge V(t,\cdot)$ for every $t>0$, and Lemma~\ref{leastall} gives $w=v$. Dini's theorem for the lower orbit and comparison give \eqref{initiallimit}. The last assertion follows by taking $D_b$ so large that $C(1+D_b)^{-2s}<1-b$ in \eqref{rate}.
\end{proof}

\section{Passage through the wall}\label{sec:pass}

\subsection*{Capacity along a path}
In the proof of \eqref{pure}, balls expanding to fill $\R^N$ were disjoint from the wall. For the next lemma we allow the wall to meet these balls in sets of small capacity.

\begin{lemma}\label{caplem}
Let $\Omega_j=\R^N\setminus K_j$ be smooth domains as above, with arbitrary translations allowed, and let $R_j\to\infty$. Suppose
\[
 \operatorname{cap}(K_j\cap\overline B_{R_j})\to0\quad\text{as }j\to\infty .
\]
If $w_j$ are stable stationary solutions in $[0,1]$, then every subsequence of their zero extensions has a further subsequence converging in $L^1_{\rm loc}(\R^N)$ to zero or to one.
\end{lemma}
\begin{proof}
Take $\zeta_j\in C_c^\infty(\R^N)$ with $\zeta_j\ge1$ near $K_j\cap\overline B_{R_j}$ and $\|\zeta_j\|_{H^1}\to0$. Choose a regular value $\alpha_j\in(1/2,1)$ and let $O_j=\{\zeta_j>\alpha_j\}$. Minimise the squared $H^1(\R^N)$ norm subject to $h\ge1$ almost everywhere in $O_j$. The constraint is closed and convex. Truncation and comparison with $\zeta_j/\alpha_j$ give a minimiser $h_j$ with
\[
 0\le h_j\le1,\quad h_j=1\ \text{on }\overline O_j,\quad
 \|h_j\|_{H^1}\le 2\|\zeta_j\|_{H^1},\qquad
 (1-\Delta)h_j=0\ \text{off }\overline O_j .
\]
The equation follows by interior variations, and continuity across $\partial O_j$ follows by the trace condition and boundary regularity on the smooth exterior. For $O_j=\varnothing$ take $h_j=0$.

Denote zero extension by a tilde. For any data $|g_j|\le1$ on $\Omega_j$, the difference $\widetilde{T_r^j g_j}-T_r^0\tilde g_j$ is caloric with zero initial trace on $B_{R_j}\setminus\overline O_j$. Its absolute value is at most two. Comparison gives
\begin{equation}\label{hbound}
 |\widetilde{T_r^j g_j}(x)-T_r^0\tilde g_j(x)|
 \le 3\left(e^r h_j(x)+\frac{|x|^2+2Nr}{R_j^2}\right)
 \quad\text{for }x\in B_{R_j},\ r>0 .
\end{equation}
Indeed the right side solves the heat equation off $\overline O_j$ and is at least three on the two boundary portions. The positive part of either signed difference minus the barrier vanishes in a collar of these portions, so the heat energy test applies even where they meet. On $\overline O_j$ the estimate follows from boundedness.

For each fixed ordinary time the error tends to zero in local $L^1$, uniformly over these inputs. Since it is bounded by two, subordination and dominated convergence give the same assertion for $\widetilde{P_t^j g_j}-P_t^0\tilde g_j$ at each $t>0$. Applying this to the stationary formula shows that $\tilde w_j$ differs in local $L^1$ by $o(1)$ from \eqref{freeexpr} with $\tilde w_j$ as input. As $f(0)=0$, zero extension commutes with $f$. The equicontinuity of \eqref{freeexpr} in Lemma~\ref{compact} gives subsequential local $L^1$ convergence and, after extraction, almost everywhere convergence. Bounded convergence in the free formula on each time interval yields a stationary limit.

To pass stability, take $\zeta\in C_c^\infty(\R^N)$ and $\zeta^j=\zeta|_{\Omega_j}$. The volume of $K_j$ in each fixed ball tends to zero by the bound on $\zeta_j$. Therefore \eqref{hbound} and bounded convergence of the free convolutions imply convergence of
$(\zeta^j,(I-T_r^j)\zeta^j)$ to its free value for each $r>0$. By spectral calculus this quantity is bounded by $\min(r\|\nabla\zeta\|_2^2,2\|\zeta\|_2^2)$, uniformly in $j$. Integration against $s r^{-1-s}/\Gamma(1-s)$ proves convergence of the forms. For the potential integral in \eqref{stabo}, extending the integral of $f'(\tilde w_j)\zeta^2$ from $\Omega_j$ to the whole space costs at most $L\|\zeta\|_\infty^2|K_j\cap\operatorname{supp}\zeta|=o(1)$. Bounded convergence then applies on the fixed support. Theorem~\ref{stable} now proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{propagate}(i)]
If the assertion failed, take blocked walls $K_j$ and paths with $R=j$ and $\eta=1/j$ in \eqref{capacity}. By \eqref{rate}, for all large $j$ the averages of the zero extension of $v_j$ over the unit balls at the two endpoints are respectively above $3/4$ and below $1/4$. The average depends continuously on the centre by $L^1$ translation continuity of $\ind_{B_1}$. Hence at some centre on the path it equals $1/2$. Translating this centre to zero contradicts Lemmas~\ref{stability} and \ref{caplem}.
\end{proof}

In particular, suppose that for a fixed path as in part (i) the intersections of the walls with the closed $R$-neighbourhood of the path eventually lie in every neighbourhood of a fixed compact set of capacity zero. A single admissible cutoff of squared norm below $\eta$ which is at least one near this compact set proves \eqref{capacity} at every centre for all sufficiently late members of the family.

\subsection*{Passage at the least radius}

We first treat a fixed wall. The two endpoints in \eqref{clearance} may be continued along horizontal rays to the left and to the right, respectively. Moving away from the slab increases the distance from each point of $K_{\rm ref}$. When $K_{\rm ref}=K$, the left limit \eqref{left} and Lemma~\ref{ball} allow us to move $\psi$ along the whole extended path. We obtain points with $v\ge m$ arbitrarily far to the right. By \eqref{rate} this proves propagation, including the case of tangency.

For the sequence in Theorem~\ref{tangent}, let $O$ be the component of $\R^N\setminus K_{\rm ref}$ containing the extended path. It contains every open ball of radius $R_0$ centred on this path. Use $T_r^O=e^{-rJ_O}$, $P_t^O=e^{-tJ_O^s}$ and $\mathcal S_O=\int_0^\infty e^{-Lt}P_t^O\,dt$. These are Dirichlet operators. The kernel of $\mathcal S_O$ is strictly positive in the connected open set $O$, as follows by comparison on smooth connected subdomains and exhaustion. Its mass at any point is at most $1/L$.

\begin{lemma}\label{dirlower}
Suppose that $w:O\to[0,1]$ and $v_j$ satisfy
\begin{equation}\label{compLocal}
 \|(w-\tilde v_j)_+\|_{L^1(Q)}\to0
 \quad\text{for every compact }Q\subset O ,
\end{equation}
where $\tilde v_j$ is the zero extension of the stationary profile for $K_j$. Under the limit assumption of Theorem~\ref{tangent}, \eqref{compLocal} holds with $w$ replaced by $\mathcal S_O G(w)$.
\end{lemma}
\begin{proof}
Fix a bounded smooth domain $B\Subset O$. We have $\operatorname{cap}(K_j\cap\overline B)\to0$. Indeed a cutoff of arbitrarily small squared $H^1$ norm is at least one on a neighbourhood of $K_0\cap\overline B$. The neighbourhood contains $K_j\cap\overline B$ for all sufficiently large $j$ by compactness and the upper limit assumption. Construct $h_j$ and $O_j$ as in Lemma~\ref{caplem} with $K_j\cap\overline B$ in place of $K_j\cap\overline B_{R_j}$. Thus $\|h_j\|_2\to0$.

Use the Neumann heat semigroup $T_r^j$ on $\Omega_j$ with input $q=\ind_B G(w)$ restricted to $\Omega_j$. The Dirichlet heat solution on $B$ vanishes on the outer boundary of $B$ and the other solution is nonnegative there. In $B\setminus\overline O_j$ comparison as in \eqref{hbound} gives
\[
 \left(e^{-rJ_B}G(w|_B)-\widetilde{T_r^j q}\right)_+
 \le \min\{L,2Le^r h_j\}\quad\text{in } B,\ r>0 .
\]
For clarity, $\partial O_j$ is covered by the strict bound on $h_j$ and the positive part has zero trace on $\partial B$. Testing on the complement of a collar of $\partial O_j$ gives the comparison. On $O_j$ boundedness suffices. The error tends to zero in $L^1(B)$ for each fixed $r$. Replacing $q$ by $G(v_j)$ in the second term increases this error in $L^1$ by at most $\Lip(G)\|(w-\tilde v_j)_+\|_{L^1(\overline B)}$, by positivity and $L^1$ contraction. Subordinate and integrate against $e^{-Lt}$, using the bound $L|B|$ for dominated convergence. This proves \eqref{compLocal} on compact subsets of $B$ for the Dirichlet resolvent on $B$ applied to $G(w|_B)$, since $v_j=\mathcal S_j G(v_j)$ with $\mathcal S_j$ the Neumann resolvent.

Exhaust $O$ by increasing smooth subdomains. The killed heat operators increase on the nonnegative input to $T_r^O$ by Dirichlet exhaustion. Equivalently, a continuous Brownian path surviving to time $r$ in $O$ has compact range in $O$ up to that time and hence survives in some domain of the exhaustion. Monotone convergence in both time integrals and then on $Q$ gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tangent} for varying walls]
Suppose that a subsequence consists of blocking walls and retain the index $j$. Choose $b\in(\max\psi,1)$ and a continuous $w_0$ with compact support far enough in the left half-space that $0\le w_0\le b\le v_j$ on its support for all $j$, by \eqref{rate}. Take $w_0=b$ on a ball of radius $R_0$ centred on the extended left ray. Define on $O$
\[
 w_{n+1}=\max\{w_0,\mathcal S_O G(w_n)\}\quad\text{for }n\ge0,\qquad
 W=\lim_{n\to\infty}w_n .
\]
The sequence increases and is bounded by one because $G$ is increasing and $G(1)=L$. By Lemma~\ref{dirlower}, \eqref{compLocal} holds for each iterate. Bounded convergence gives $W=\max\{w_0,\mathcal S_O G(W)\}$. Thus $W$ is continuous and positive in $O$ by interior heat regularity and kernel positivity. By the right-hand estimate in \eqref{rate}, each $w_n$ and hence $W$ is bounded by $C(1+x_1-M)^{-2s}$ on $O\cap\{x_1>M\}$. Indeed \eqref{compLocal} gives this bound almost everywhere on compact subsets, and continuity gives it everywhere.

Suppose $z$ is on the path and $W\ge\psi_z$ on $O$. Then Dirichlet domination on $B_{R_0}(z)$ gives
\[
 W-\psi_z\ge \mathcal S_O\big(\ind_{O\setminus B_{R_0}(z)}G(W)\big)>0
 \quad\text{in } B_{R_0}(z) .
\]
On the compact set $\{\psi_z\ge\delta/2\}$ the right side has a positive minimum. By uniform continuity of the zero extension of $\psi$, for nearby centres $z'$ on the path the order holds wherever $\psi_{z'}\ge\delta$. Any violation then has both values in $[0,\delta]$. Since $\psi_{z'}\le\mathcal S_O G(\psi_{z'})$ and $W\ge\mathcal S_O G(W)$,
\[
 \|(\psi_{z'}-W)_+\|_\infty
 \le(1-\kappa/L)\|(\psi_{z'}-W)_+\|_\infty .
\]
This proves openness of the order along the path using only interior compact sets. Closedness follows by uniform translation continuity. Starting with the ball in the definition of $w_0$, we obtain $W\ge\psi_z$ arbitrarily far along the right ray, contradicting the uniform right bound.
\end{proof}

\subsection*{Small transverse projection}
We compare the ordinary Neumann heat evolution of planar data with line heat. Integrating by parts on the lines which miss the wall reduces the error to an integral over $\Pi K$.

\begin{lemma}\label{projlem}
Let $K_j$ satisfy \eqref{slab} for the same $M$, and suppose
\begin{equation}\label{proj0}
 |(\Pi K_j)\cap B'_r(0)|\to0\quad\text{for each }r>0 .
\end{equation}
Let $g:\R\to[0,1]$ be bounded and measurable. Let $U_j$ and $U^0$ solve \eqref{mild} in $\Omega_j$ and on the line, respectively, from the common data $g(x_1)$ and $g$. For any $t>0$ and $r>0$,
\[
 \int_{\Omega_j\cap B_r}|U_j(t,x)-U^0(t,x_1)|^2\,dx\to0
 \quad\text{as }j\to\infty .
\]
\end{lemma}
\begin{proof}
Use the weight $\omega$ in \eqref{weighted}, and write $\|h\|_j=\|\omega h\|_{L^2(\Omega_j)}$. On uniformly bounded families, convergence to zero in this norm is equivalent to convergence to zero in $L^2(\Omega_j\cap B_r)$ for every $r$. Testing the ordinary heat equation with $\omega^2$ times the solution and using cutoffs as in \eqref{weighted} gives
\begin{equation}\label{weightedheat}
 \|T_\tau^j h\|_j\le e^\tau\|h\|_j\quad\text{for }\tau>0.
\end{equation}
In fact $|\nabla\omega|\le\omega$, and after removal of cutoffs the right side in the energy identity is $\|T_\tau^j h\,\nabla\omega\|_2^2$.

For a smooth planar $g$ with bounded first two derivatives put $a(\tau,z)=T_\tau^0g(z)$ using line heat, and $p=T_\tau^j g-a(\tau,x_1)$. The difference starts from zero. In its weak heat equation the forcing tested against $\psi$ is
\[
 -\int_{\Omega_j}(a_{zz}\psi+a_z\partial_1\psi)\,dx .
\]
For compactly supported tests up to the boundary the integral in $x_1$ vanishes for almost every $y\notin\Pi K_j$. Put
\[
 b_j=\int_{\R\times\Pi K_j}\omega^2\,dx .
\]
Then $b_j\to0$ by \eqref{proj0} and integrability of the weight. Taking $\psi=\omega^2p$ bounds the absolute value of the forcing by
$C_g\sqrt{b_j}(\|\omega p\|_2+\|\nabla(\omega p)\|_2)$, since the two derivatives of $a$ are bounded by those of $g$. This test is justified first with $\chi_i^2\omega^2p$ and then by $i\to\infty$. The additional cutoff terms are bounded by Young's inequality and $C_g i^{-2}\|\omega\|_2^2$, using boundedness of $p$. The energy identity and Young's inequality yield
\[
 \frac{d}{d\tau}\|\omega p\|_2^2+\|\nabla(\omega p)\|_2^2
 \le C\|\omega p\|_2^2+C_g b_j .
\]
Thus $\|T_\tau^jg-T_\tau^0g\|_j\to0$ for every fixed $\tau$. For bounded measurable $g$, approximate by uniformly bounded smooth functions of $x_1$ in $L^2(\R^N,\omega^2\,dx)$. Use \eqref{weightedheat} on $\Omega_j$ and in free space, where the free heat evolution of planar data is the line evolution. This proves the same convergence for such $g$.

More generally, if $h_j$ are uniformly bounded and $\|h_j-g(x_1)\|_j\to0$, \eqref{weightedheat} and the preceding result give $\|T_\tau^jh_j-T_\tau^0g\|_j\to0$ at every fixed $\tau>0$. Contractivity in the supremum norm bounds this last norm by a constant independent of $\tau,j$. Averaging this bound and the convergence in \eqref{sub}, we obtain
\[
 \|P_t^jh_j-P_t^0g\|_j\to0\quad\text{for each fixed }t>0 .
\]
Finally iterate \eqref{mild} starting with the initial function as the zeroth iterate. At each fixed iteration the inputs are uniformly bounded on finite intervals, and the last convergence passes through the time integral by dominated convergence and the Lipschitz bound for $f$. On $[0,T]$ the successive differences are bounded in supremum norm by $C_T(LT)^n/n!$ at iteration $n$, uniformly in $j$. Letting $n\to\infty$ proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{propagate}(ii)]
If the assertion failed, take $R'=j$ and $\eta'=1/j$ and translate the transverse centres to zero. We obtain blocked walls satisfying \eqref{proj0}. Choose $0<\epsilon<\delta$. By \eqref{rate} there exists $D>0$ independent of $j$ such that $v_j\ge1-\epsilon$ for $x_1\le-D$. Take $t_*<0$ so negative that $\phi(-D-ct_*)\le\epsilon$. Then
\[
 g(x_1)=[\phi(x_1-ct_*)-\epsilon]_+\le v_j(x)
 \quad\text{for }x\in\Omega_j .
\]
For the solutions in Lemma~\ref{projlem} comparison gives $U_j(t,x)\le v_j(x)$. On the line,
\[
 U^0(t,z)\ge
 \phi\left(z-ct_*-ct+B\epsilon(1-e^{-\kappa t})/\kappa\right)
       -\epsilon e^{-\kappa t}\quad\text{for }t\ge0,\ z\in\R
\]
with $B$ sufficiently large. Indeed the residual of the right side divided by $\epsilon e^{-\kappa t}$ is $B\phi'+\kappa+f'(\zeta)$ with $\zeta$ between the profile value and its perturbation. Use \eqref{ends} near the endpoints and the positive minimum of $-\phi'$ elsewhere. The differential inequality implies the mild one by spatial mollification with the actual forcing and passage to the limit, as in the proof of Lemma~\ref{linewave}.

By \eqref{rate} choose $d>0$ with $v_j\le1/4$ on
$[M+d,M+d+1]\times B'_1(0)$ for every $j$. The line estimate gives $U^0(T,\cdot)\ge3/4$ on the same interval of first coordinates for some fixed $T$. The cylinder has positive volume and is contained in every $\Omega_j$. The difference is at least $1/2$ there, contradicting Lemma~\ref{projlem}.
\end{proof}

\section{Blocking and the state near the wall}\label{sec:block}

For a periodic wall we may work on the quotient of $\Omega$ by $\{0\}\times\Lambda$. In this section the same symbols denote the domain and operators on that quotient whenever a period cell is used. A bounded heat solution on the quotient lifts to the Neumann heat solution from the lifted data, by local testing and the uniqueness argument \eqref{weighted}. Formula \eqref{sub} therefore gives the same assertion for $P_t$. In the proof of \eqref{weighted} on the quotient one uses $\sqrt{1+x_1^2}$ in the exponent and cuts off in $x_1$ only.

The stationary comparison function will be close to one on the left and zero on the right. We take variations about a prescribed function $g$ with these end values. The following construction also applies when the region where $g=0$ is a bounded cavity.

Let $X=D(H^{s/2})$ with $\|h\|_X^2=\|h\|_2^2+\|H^{s/2}h\|_2^2$. We use a partition of $\Omega$ into measurable sets $D,U,V$ up to null sets. Suppose $D$ is open and admits a simultaneous bounded extension in $L^2$ and $H^1$, and $|U|<\infty$. Let $g\in H^1_{\rm loc}(\Om)$ satisfy
\begin{equation}\label{connect}
 0\le g\le1,\qquad g=0\ \text{on }D,\quad g=1\ \text{on }V,\qquad
 \lambda=|U|+\int_\Omega|\nabla g|^2\,dx<\infty .
\end{equation}
Here local $H^1$ up to the boundary means that every smooth compactly supported cutoff times $g$ belongs to $H^1(\Omega)$.

\begin{lemma}\label{affine}
For $1/2<s<1$ there is $z\in L^2(\Omega)$ with $\|z\|_2\le\|\nabla g\|_2$ such that
\begin{equation}\label{aff}
 g-L\mathcal Sg=H^{s-1/2}\mathcal S z\quad\text{in }L^2(\Omega).
\end{equation}
\end{lemma}
\begin{proof}
Since $\|H^{1/2}\psi\|_2=\|\nabla\psi\|_2$ for $\psi\in H^1(\Omega)$, Riesz representation on the closure of the range of $H^{1/2}$ gives $z$ with the required bound and
\[
 (z,H^{1/2}\psi)=\int_\Omega \nabla g\cdot\nabla\psi\,dx
 \quad\text{for }\psi\in H^1(\Omega).
\]
For $r>0$ define $m_r(\lambda)=(1-e^{-r\lambda})/\sqrt\lambda$ for $\lambda>0$, $m_r(0)=0$, and $d_r=m_r(H)z$. Spectral calculus gives
\[
 \|d_r\|_2\le\sqrt r\,\|z\|_2,\quad
 \|H^{1/2}d_r\|_2\le\|z\|_2,\quad
 \|\partial_r d_r\|_2\le Cr^{-1/2}\|z\|_2 .
\]
The scalar identity $\partial_r m_r(\lambda)+\lambda m_r(\lambda)=\sqrt\lambda$ gives
\[
 (\partial_r d_r,\psi)+(\nabla d_r,\nabla\psi)
 =\int_\Omega\nabla g\cdot\nabla\psi\,dx
 \quad\text{for }\psi\in H^1(\Omega).
\]
Thus $g-d_r$ solves the ordinary Neumann heat equation locally with initial trace $g$. The difference $g-d_r-T_rg$ has bounded weighted $L^2$ norm on finite time intervals by the first estimate for $d_r$. Applying \eqref{weighted} to both signs of the difference proves $g-T_rg=d_r$.

We have
\[
 \E\sqrt{S_t}=\frac1{2\sqrt\pi}\int_0^\infty
 (1-e^{-t\lambda^s})\lambda^{-3/2}\,d\lambda=C_s t^{1/(2s)}
 \quad\text{for }t>0 ,
\]
by the scalar integral for the square root and \eqref{sub}. The integral is finite since $s>1/2$. We may therefore average $d_{S_t}$ in $L^2$ and then integrate against $Le^{-Lt}\,dt$. The left side gives $g-L\mathcal Sg$, as is seen by testing against bounded compactly supported functions. The spectral multiplier on $z$ is
\[
 \int_0^\infty Le^{-Lt}\frac{1-e^{-t\lambda^s}}{\sqrt\lambda}\,dt
 =\frac{\lambda^{s-1/2}}{L+\lambda^s}\quad\text{for }\lambda>0 ,
\]
with value zero at $\lambda=0$. This proves \eqref{aff}.
\end{proof}

\begin{lemma}\label{min}
For $1/2<s<1$, under \eqref{connect}, there are $\lambda_0,C>0$ such that for $\lambda<\lambda_0$ there is a stationary solution $w$ with
\begin{equation}\label{near}
 w-g\in X,\qquad \|w-g\|_X^2\le C\lambda .
\end{equation}
The constants depend only on $N,s,f$ and the extension bounds for $D$ and, on the quotient, the fixed lattice.
\end{lemma}
\begin{proof}
For $0<p<2N/(N-2s)-2$ we have
\begin{equation}\label{embed}
 \|h\|_{L^{2+p}(D)}\le C_E\|h\|_X .
\end{equation}
Indeed, restriction from $\Omega$ to $D$ has norm at most one in both $L^2$ and $H^1$. Interpolate these two maps at exponent $s$ and use the extension on $D$ and Sobolev embedding \cite{BL,AF}. On $\Omega$ the interpolated norm is equivalent to $\|\cdot\|_X$, with constants depending only on $s$, since $D(H^{1/2})=H^1(\Omega)$ and $(1+r)^s$ is comparable to $1+r^s$ for $r\ge0$. This follows also by interpolation of weighted $L^2$ spaces in the spectral representation. Restriction to interior balls likewise gives compactness in $L^2_{\rm loc}(\Omega)$ for bounded sequences in $X$. Fix one such $p$ depending only on $N,s$. Then $C_E$ depends only on $N,s$, the extension bound $C_D$ and, on the quotient, the lattice.

Take $z$ from Lemma~\ref{affine}.
Minimise the functional
\begin{equation}\label{energy}
 \mathcal J(h)=\tfrac12\|H^{s/2}h\|_2^2+
 (z,H^{s-1/2}h)_{L^2}+
 \int_\Omega\big(F(g)-F(g+h)\big)\,dx
\end{equation}
over a small closed ball about zero in $X$. Since $0<s-1/2<s/2$, the absolute value of the linear term is at most $\sqrt\lambda\|h\|_X$. The integrand is bounded in absolute value by $|f(g)h|+Lh^2/2$, with $f(g)$ supported in $U$ up to null sets. The same Taylor bound gives continuous differentiability on $X$.

By \eqref{bist} the strict global maximum of $F$ is attained at one. From the endpoint derivatives and the quadratic expressions for $F$ on the two exterior rays, there are $a,C_1>0$ such that
\begin{equation}\label{pot}
 \begin{aligned}
 -F(r)&\ge a r^2-C_1|r|^{2+p},\\
 F(1)-F(1+r)&\ge a r^2,\\
 F(b)-F(b+r)&\ge a r^2-C_1|r|
 \end{aligned}
 \quad\text{for }r\in\R,\ 0\le b\le1 .
\end{equation}
For the first bound use Taylor's formula at zero and increase $C_1$ away from zero. For the second, the quotient by $r^2$ has positive limits at zero and at both infinities. The last bound follows from the quadratic growth for large $|r|$ and boundedness of $f$ on compact intervals.

Apply the three bounds on $D,V,U$, respectively. Using \eqref{embed} and $\|h\|_{L^1(U)}\le |U|^{1/2}\|h\|_2$, choose $\rho_0>0$ with $C_1 C_E^{2+p}(2\rho_0)^p\le a_0$, where $a_0=\min(a,1/2)/2$. Then
\begin{equation}\label{coercive}
 \mathcal J(h)\ge a_0\|h\|_X^2-C_2\sqrt\lambda\|h\|_X
 \quad\text{for }\|h\|_X\le2\rho_0 .
\end{equation}

Let $(h_j)$ be a minimising sequence on $\|h\|_X\le\rho_0$. Passing to a subsequence, we have $h_j\rightharpoonup h$ in $X$ and $h_j\to h$ locally in $L^2(\Omega)$. Write $r_j=h_j-h$. Since
\[
 |F(g+h+r_j)-F(g+h)-F(g+r_j)+F(g)|\le L|h||r_j|,
\]
local convergence and the $L^2$ tail of $h$ imply $\mathcal J(h_j)=\mathcal J(h)+\mathcal J(r_j)+o(1)$. In \eqref{energy} for $r_j$ the linear term tends to zero by weak convergence. Also $\int_U |r_j|\to0$ by local convergence and $|U|<\infty$, using compact exhaustion of $\Omega$. Thus \eqref{pot} and the choice of $\rho_0$ give $\liminf_j\mathcal J(r_j)\ge0$. It follows that $h$ minimises $\mathcal J$. As $\mathcal J(h)\le\mathcal J(0)=0$, \eqref{coercive} yields $\|h\|_X\le C_2\sqrt\lambda/a_0$. For sufficiently small $\lambda$ this places $h$ inside the ball, so
\[
 (H^{s/2}h,H^{s/2}\psi)+(z,H^{s-1/2}\psi)
   =(f(g+h),\psi)\quad\text{for }\psi\in X ,
\]
where the inner products are in $L^2(\Omega)$. Taking $\psi=\mathcal S b$ for arbitrary $b\in L^2$ gives
\[
 h=\mathcal S(Lh+f(g+h))-H^{s-1/2}\mathcal S z .
\]
In view of \eqref{aff}, $w=g+h$ satisfies $w=\mathcal S G(w)$ in $L^\infty+L^2$. By monotonicity of $G$, its linear expressions on the exterior rays and $L\mathcal S1=1$,
\[
 w_-\le(L+f'(0))\mathcal S w_-,\qquad
 (w-1)_+\le(L+f'(1))\mathcal S(w-1)_+ .
\]
Both left sides are bounded by $|h|\in L^2$. Since $\|\mathcal S\|_{2\to2}\le1/L$, \eqref{bist} forces them to vanish. Thus $0\le w\le1$ and the resolvent identity proves stationarity. The bound on $\|h\|_X$ is \eqref{near}.
\end{proof}

When $g-1\in H^1(\Omega)$ and $0<s\le1/2$, we have a useful variant of Lemma~\ref{min}. With $b_g=H^s(g-1)$ we may use
\begin{equation}\label{localmass}
 \lambda_s=|U|+\|b_g\|_2^2,\qquad
 \|b_g\|_2^2\le\|g-1\|_2^{2-4s}\|\nabla g\|_2^{4s}
 \quad\text{for }0<s\le1/2 ,
\end{equation}
in place of $\lambda$ in the smallness assumption and in \eqref{near}. At $s=1/2$ the first factor in the bound is one. The estimate is H\"older's inequality for the moment of order $2s$ of the spectral measure. Use $(b_g,h)$ as the linear term in \eqref{energy}. Its absolute value is bounded by $\sqrt{\lambda_s}\|h\|_X$, and $g-L\mathcal Sg=\mathcal S b_g$ by conservation. The first variation now gives $h=\mathcal S(Lh+f(g+h)-b_g)$, yielding the same resolvent comparison. The embedding \eqref{embed}, compactness and estimates \eqref{pot} used above hold throughout $0<s<1$.

\begin{lemma}\label{endsw}
Suppose $w$ is a stationary solution on $\Omega$ or on the quotient and $w-\ell_0$ is square integrable on one of the half-spaces $x_1<0$ or $x_1>M$, with $\ell_0\in\{0,1\}$. Then $w\to\ell_0$ uniformly at that end.
\end{lemma}
\begin{proof}
Translate a sequence of points escaping through the end to the origin, lifting to the full domain in the periodic case. Lemma~\ref{compact} gives locally uniform subsequential convergence. On each fixed ball the translated $L^2$ norms of $w-\ell_0$ tend to zero by the assumed tail integrability. In the periodic case a ball of fixed radius meets a bounded number of cells after reduction of its centre modulo the lattice. Every limit is therefore $\ell_0$, which gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{blocking} for $1/2<s<1$]
With $D,U$ as defined before the theorem, set
\[
 g(x)=\min\{1,\max\{0,(b-x_1)/(b-a)\}\}
 \quad\text{for }x\in\Omega .
\]
Then $\lambda=(1+(b-a)^{-2})|U|$ in \eqref{connect}. By Lemmas~\ref{min} and \ref{endsw}, \eqref{narrow} gives a stationary solution $w$ tending uniformly to one on the left and zero on the right. Lift it in the periodic case. Minimality gives $v\le w$, so \eqref{rate} holds with $\ell=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{blocking} for $0<s\le1/2$]
We use a stationary supersolution with a small positive limit on the right. Fix $\varepsilon>0$ so small that $f+\varepsilon$ has zeros $a_-\in(0,\theta/2)$ and $a_+>1$ close to zero and one, respectively, with negative derivatives there. Put $d=a_+-a_-$ and set
\[
 \widehat f(q)=d^{-1}\big(f(a_-+dq)+\varepsilon\big)
 \quad\text{for }0\le q\le1 .
\]
Extend $\widehat f$ linearly with its endpoint slopes. The function $\widehat F(q)=\int_0^q\widehat f(r)\,dr$ has its strict global maximum at one. Indeed, as $\varepsilon\downarrow0$ we have $\widehat f\to f$ in $C^1([0,1])$, and $\widehat f$ is positive immediately to the left of one on a fixed interval by the derivative bound there. On the remaining compact interval the assertion follows from $F(1)>F(q)$ for $q<1$. These properties imply \eqref{pot} for $\widehat F$ by the same quadratic estimates.

Choose $0<\tau<1$ with $\tau^s d<\varepsilon$. Define
\[
 \Psi_\tau(\lambda)=(\lambda+\tau)^s-\tau^s
 \quad\text{for }\lambda\ge0,\qquad
 A_\tau=\Psi_\tau(H),\quad P_t^\tau=e^{-tA_\tau}
 \quad\text{for }t>0 .
\]
By \eqref{sub},
\begin{equation}\label{tiltheat}
 P_t^\tau h=e^{t\tau^s}\E\big[e^{-\tau S_t}T_{S_t}h\big]
 \quad\text{for }t>0 .
\end{equation}
This formula on bounded inputs preserves positivity and constants. With $\widehat L=1+\|\widehat f'\|_\infty$ write $\mathcal S_\tau=(\widehat L+A_\tau)^{-1}$, given by integration of $P_t^\tau$ against $e^{-\widehat L t}\,dt$. Since
\[
 0\le\lambda^s-\Psi_\tau(\lambda)\le\tau^s\quad\text{for }\lambda\ge0,
\]
we have $D(A_\tau^{1/2})=X$ with equivalent norms. Moreover the function $M_\tau(\lambda)=\Psi_\tau(\lambda)/\sqrt\lambda$ for $\lambda>0$, with $M_\tau(0)=0$, is bounded, since $s\le1/2$.

Take the same $g$ as in the preceding proof and $z$ from the ordinary heat construction in Lemma~\ref{affine}. Averaging the identity $g-T_rg=m_r(H)z$ from that proof in \eqref{tiltheat} and then in the resolvent gives
\begin{equation}\label{tiltaff}
 g-\widehat L\mathcal S_\tau g=M_\tau(H)\mathcal S_\tau z .
\end{equation}
Here $m_r(\lambda)=(1-e^{-r\lambda})/\sqrt\lambda$ in the ordinary heat identity. The averaging is justified in $L^2$ by $\|m_r(H)z\|_2\le\sqrt r\,\|z\|_2$, boundedness of $\sqrt r\,e^{-\tau r}$ and $\widehat L>\tau^s$.

On a small closed ball about zero in $X$ minimise
\[
 \tfrac12\|A_\tau^{1/2}h\|_2^2+(M_\tau(H)z,h)_{L^2}
     +\int_\Omega\big(\widehat F(g)-\widehat F(g+h)\big)\,dx .
\]
The linear term is bounded by $C_\tau\sqrt\lambda\|h\|_X$ with $\lambda=(1+(b-a)^{-2})|U|$ as in \eqref{connect}. Norm equivalence, \eqref{embed} and the bounds for $\widehat F$ give \eqref{coercive} with adjusted constants. For weak remainders the quadratic form splits by weak convergence in $X$, the linear term tends to zero, and the potential estimate of Lemma~\ref{min} is unchanged. Thus the minimum is attained in the interior for all sufficiently small $\lambda$. Testing the first variation with $\mathcal S_\tau b_0$ for $b_0\in L^2$ and using \eqref{tiltaff} gives
\[
 Y=\mathcal S_\tau\big(\widehat L Y+\widehat f(Y)\big),\qquad Y=g+h .
\]
The comparison with zero and one after \eqref{coercive} applies because $\|\mathcal S_\tau\|_{2\to2}\le1/\widehat L$. Hence $0\le Y\le1$, and $Y$ is stationary for $A_\tau$ with reaction $\widehat f$. The choices of $\varepsilon,\tau$ depend only on $s,f$, so the smallness threshold has the asserted dependence.

To check the end limits, let $p=Y$ on the whole domain for the right limit and $p=1-Y$ for the left limit. In either case $p$ is square integrable on the corresponding end since $h\in X$. In the periodic case lift to the full domain. The $L^2$ norm on balls of fixed radius tends uniformly to zero as their centres escape through the end, as in Lemma~\ref{endsw}. For any fixed $t>0$, this implies $P_tp\to0$ there by \eqref{remote}, since the free kernel is bounded and integrable. By \eqref{tiltheat} the same holds for $P_t^\tau p$. The stationary formula bounds $p$ by $P_t^\tau p+t\|\widehat f\|_{L^\infty([0,1])}$. Sending $t\downarrow0$ gives the desired limits.

Put $w=a_-+dY$. Then $w$ solves the stationary mild equation for $A_\tau$ with right side $f(w)+\varepsilon$. By \eqref{gen} the difference $A-A_\tau$ extends to the bounded operator
\[
 D_\tau q=\frac{s}{\Gamma(1-s)}\int_0^\infty
 (1-e^{-\tau r})(q-T_rq)\,\frac{dr}{r^{1+s}} .
\]
The measure in this integral has mass $\tau^s$. Since $a_-\le w\le a_+$, we have $D_\tau w\ge-\tau^s d>-\varepsilon$. Spectral calculus gives
\[
 P_t^\tau q=P_t q+\int_0^t P_{t-r}D_\tau P_r^\tau q\,dr
 \quad\text{for }t>0 .
\]
The identity for $q\in L^2\cap L^\infty$ passes to all bounded data by truncation in space and bounded convergence in the kernels.
Substitution in the stationary mild equation for $w$ and Fubini's theorem now yield
\[
 w=P_t w+\int_0^tP_{t-r}\big(f(w)+\varepsilon+D_\tau w\big)\,dr
 \quad\text{for }t>0 .
\]
The extra term $\varepsilon+D_\tau w$ is positive. Thus $w$ is a supersolution for the original equation. Since $w\to a_+>1$ uniformly on the left, it dominates $\psi_z$ with $z_1$ sufficiently negative. Comparison with the increasing solution from $\psi_z$ yields $v\le w$. On the right $w\to a_-<1$, so Theorem~\ref{dichotomy} gives $\ell=0$.
\end{proof}

The period in the periodic criterion is fixed. In dimension two, take $M=1$ and disks of radius $p^2$ centred at $(1/2,kp)$, $k\in\mathbb Z$, with $0<p<1/4$. For $a=0$, $b=1$ the right half-plane is fixed and the area of $U$ per period is at most $p$. Yet the projected length on $(-R',R')$ is at most $2p^2(2R'/p+3)$. By Theorem~\ref{propagate}(ii) these walls allow propagation for all small $p$.

For an example take $M=1$ and choose a smooth nonincreasing function $\chi:[0,\infty)\to[0,1]$ equal to one near zero and zero on $[1,\infty)$. For $\epsilon>0$ set
\[
 K_\epsilon=\{(x_1,y):0\le x_1\le1,\quad
 x_1(1-x_1)|y|^2\ge\epsilon^2\chi(|y|)\}.
\]
At a boundary point inside the slab the derivative of the defining difference in $|y|$ is positive. At either face its $x_1$ derivative is nonzero. Thus the boundary is smooth, and the complement is connected through the axis $y=0$. Taking $a=0,b=1$, we have $D=\{x_1>1\}$ and $|U|\to0$ by dominated convergence on $(0,1)\times B'_1(0)$. Repeating this opening about the points of $3\mathbb Z^{N-1}$ and keeping the slab solid elsewhere gives a periodic example with the same limit per cell.

\subsection*{A sequence of blocking walls}

\begin{proof}[Proof of Theorem~\ref{hauscounter}]
Write $z=x_1$ and $d(y)=\dist(y,2\mathbb Z)$. For $l>0$ and a continuous function $h:\R\to(0,1]$ equal to one off $(0,l)$ and strictly less than one there, put
\[
 K[h,l]=\{(z,y):0\le z\le l,\ d(y)\ge h(z)\},
 \qquad Q[h]=\{(z,y):|y|<h(z)\}.
\]
We use the period cell $-1<y<1$. Below $h$ is smooth in $(0,l)$ and $1-h$ is a positive multiple of the square root of the distance to the endpoint near either end inside $(0,l)$. Thus the two arcs meeting at each tip form a smooth parabola. Each wall has uniformly smooth boundary by periodicity, and its complement is connected through the channels about $y\in2\mathbb Z$ and the two open half-planes. The cell $Q[h]$ is Lipschitz, with right angles where the arcs meet $y=\pm1$.

Fix a continuous increasing function $\chi:[0,1]\to[0,1]$, smooth on $(0,1]$, equal to a positive multiple of $\sqrt t$ near zero, with $\chi(1)=1$ and all positive order derivatives zero at one. It can be obtained by integrating $t^{-1/2}$ times a smooth cutoff positive on $[0,1)$, equal to one near zero and vanishing to every order at one, and normalising the integral. Let $\xi:[0,1]\to[0,1]$ be a smooth increasing function from zero to one with all positive order derivatives zero at both endpoints. For $0<m<1/4$ and integers $n\ge2$ put $l_n=6+n$ and
\[
 h_n(z)=
 \begin{cases}
  1-(1-m)\chi(z) &\text{for }0\le z\le1,\\
  m &\text{for }1\le z\le5,\\
  m+(1-1/n-m)\xi((z-5)/n) &\text{for }5\le z\le5+n,\\
  1-n^{-1}\chi(l_n-z)&\text{for }5+n\le z\le l_n,\\
  1 &\text{otherwise}.
 \end{cases}
\]

We claim that for each fixed $m$, propagation occurs for $K[h_n,l_n]$ for all large $n$. Write $V_n$ for the orbit \eqref{seedall} on the exterior and $v_n$ for its limit profile. Since $h_0$ is planar, uniqueness in the initial-value problem and Lemma~\ref{leastall} give invariance of $V_n$ and $v_n$ under reflection in $y=\pm1$. Their restrictions to $Q[h_n]$ solve the corresponding equations for the Neumann Laplacian on that cell. Indeed, even reflection of an ordinary heat solution across the flat sides gives the full heat solution by the weak heat equation and \eqref{weighted}. To verify the weak equation, sum the restrictions of the reflected tests on the cell and use equality of the traces of the reflected solutions on the flat sides. Identity \eqref{sub} then gives the assertion for fractional heat. The proof of Lemma~\ref{stability} on the cell yields \eqref{stabo} there, since $v_n-V_n(t,\cdot)$ is strictly positive for $t>0$ on compact subsets of the closed cell by restriction from the full domain.

Suppose that a subsequence blocks. By \eqref{rate} and continuity there are $a_n$ bounded below such that
\[
 \frac1{2m}\int_{-1}^1\int_{-m/2}^{m/2}v_n(a_n+z,y)\,dy\,dz=\frac12 .
\]
After taking a subsequence either $a_n\to a\in\R$ or $a_n\to+\infty$. In the first case $h_n(a_n+\cdot)$ tends locally uniformly to $h_\infty(a+\cdot)$, where $h_\infty$ equals $h_n$ on $(-\infty,1]$ and $m$ on $[1,\infty)$. In the second case we may assume $h_n(a_n)\to b_0\in[m,1]$. On compact intervals the oscillation of $h_n(a_n+\cdot)$ tends to zero by the $O(1/n)$ derivative bound on the long increasing part and the total increase $1/n$ on the last cap. The limit is then the constant $b_0$.

Let $Q$ be the cell defined by the limiting width. On each compact subset of $Q$ we have compactness of $v_n(a_n+\cdot,\cdot)$ by the short-time approximation in the proof of Corollary~\ref{closedwall}. Pass to a locally uniform limit $W$. The short-time approximation uses only interior balls and therefore applies on these cells. The translated cells contain every compact subset of $Q$ eventually, and their characteristic functions converge locally in $L^1$ to that of $Q$. Hence the zero extensions of the profiles converge locally in $L^2$. The proof of resolvent and heat convergence in Corollary~\ref{closedwall} applies to these cells, since the limiting Lipschitz cell admits $H^1$ extension. Consequently $W$ is stationary on $Q$. For restrictions of each fixed $\zeta\in C_c^\infty(\R^2)$ the ordinary heat convergence also gives convergence of the quadratic forms in \eqref{gen}, by the integrable majorant
\[
 c_s r^{-1-s}\min\{r\|\nabla\zeta\|_2^2,2\|\zeta\|_2^2\}
 \quad\text{for }r>0 .
\]
The potential term converges by bounded convergence. Thus $W$ is stable, and its average on $(-1,1)\times(-m/2,m/2)$ equals $1/2$.

When $a_n\to a$, the first component of the exterior normal to $Q$ is nonnegative almost everywhere, because the width is nonincreasing. For bounded smooth nonincreasing line data $q$, line heat at $(r,z)$ has nonpositive outer normal derivative on $Q$. By \eqref{weighted} and \eqref{sub}, the fractional line evolution is bounded above by the Neumann fractional evolution of $q(z)$ on $Q$. The same holds for bounded uniformly continuous nonincreasing $q$ by approximation. In particular $\phi(z-ct)$ is a subsolution on $Q$, by \eqref{damped} applied to the line wave and the same comparison for $G(\phi)$. By \eqref{rate}, $W\to1$ uniformly as $z\to-\infty$. Choose $d>0$ with $W\ge1-\delta$ on $z<-d$. For all sufficiently negative $t$, $\phi(z-ct)\le\delta$ on $z\ge-d$. Thus wherever the wave exceeds $W$ both values lie in a common interval of \eqref{ends}. Apply \eqref{decayorder} from arbitrarily early times and then use comparison. We obtain $W\ge\phi(z-ct)$ for every $t$, hence $W=1$ by letting $t\to\infty$.

When $a_n\to+\infty$ we have $Q=\R\times(-b_0,b_0)$. Reflect $W$ evenly and repeatedly in the two sides to obtain a stationary solution $\widehat W$ on $\R^2$. We verify its stability. Let $\mathcal G$ be the group generated by the two reflections and put
\[
 \eta(x)=\left(\sum_{g\in\mathcal G}\zeta(gx)^2\right)^{1/2}
 \quad\text{for }x\in Q,\quad \zeta\in C_c^\infty(\R^2).
\]
Only finitely many summands can be nonzero on $Q$. Thus $\eta\in H^1(Q)$ is admissible by extension and smooth approximation. Write $p_r$ for the planar heat kernel. The Neumann heat kernel on $Q$ is $\sum_{k\in\mathcal G}p_r(x,kx')$ by even reflection and uniqueness. Tiling $\R^2$ by the images of $Q$ and using Cauchy-Schwarz in $g$ yields
\[
 \begin{aligned}
 (\zeta,T_r^0\zeta)
 &=\iint\limits_{Q\times Q}\sum_{k\in\mathcal G}p_r(x,kx')
     \sum_{g\in\mathcal G}\zeta(gx)\zeta(gkx')\,dx\,dx'\\
 &\le (\eta,T_r^Q\eta)\quad\text{for } r>0 ,
 \end{aligned}
\]
where $T_r^Q$ denotes Neumann heat. The squared norms agree, and
$\int_{\R^2} f'(\widehat W)\zeta^2=\int_Q f'(W)\eta^2$.
Thus \eqref{gen} and stability on $Q$ give \eqref{stab0} for $\widehat W$. By Theorem~\ref{stable}, $W$ equals zero or one. Both alternatives for the translations contradict the average $1/2$. This proves the claim.

To construct the approximating walls, put $b=3+m$ and let $h_*$ agree with $h_n$ up to $z=3$, with $h_*(z)=1-(1-m)\chi((b-z)/m)$ for $3\le z\le b$ and $h_*=1$ for $z>b$. Then $K_*=K[h_*,b]\subset K[h_n,l_n]$ for every $n$. For fixed $n$ write $K=K[h_n,l_n]$. In the quotient of period two choose a finite $1/j$-net for $K\setminus K_*$ with centres in $(\operatorname{int}K)\setminus(K_*\cup\{z=b\})$. Such centres are dense in the difference by the defining inequalities. About the centres take closed disks of positive radii so small that their concentric doubles are disjoint and contained in this same open set. Choose radii smaller than $1/8$. Let $K_j$ be the periodic lift of the union of these disks and $K_*$. Each wall is smooth and has connected exterior, since paths can be diverted through the disjoint annuli around the disks. Moreover $K_j\subset K$ and the Hausdorff distance is at most $1/j$, since the distance on the quotient is the infimum of the distances between lifts.

The two geometries used in this construction are shown in Figure~\ref{fighorn}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,x=.93cm,y=1cm]
 \foreach \u in {0,-3.25}{
  \draw[guide] (-.5,\u+1.12) to (11.8,\u+1.12);
  \draw[guide] (-.5,\u-1.12) to (11.8,\u-1.12);
  \draw[flow] (-.70,\u) to (1.63,\u);
  \node[left] at (-.50,\u+1.12) {$1$};
  \node[left] at (-.50,\u-1.12) {$-1$};
 }
 \foreach \v in {-1,1}{
  \begin{scope}[yscale=\v]
   \draw[body] (0,1.12) .. controls (0,.50) and (.49,.20) .. (1.18,.20)
     to (4.20,.20) .. controls (7.16,.20) and (8.13,1.01) .. (10.35,1.01)
     .. controls (10.73,1.01) and (11.1,1.02) .. (11.1,1.12) to cycle;
  \end{scope}
  \begin{scope}[shift={(0,-3.25)},yscale=\v]
   \draw[body] (0,1.12) .. controls (0,.50) and (.49,.20) .. (1.18,.20)
      to (2.84,.20) .. controls (3.25,.20) and (3.37,.52) .. (3.37,1.12) to cycle;
   \foreach \xx in {3.60,3.91,...,10.20}{
    \foreach \yy in {.32,.56,.8,1.04}{
      \pgfmathsetmacro{\uu}{max(0,min(1,(\xx-4.2)/6.15))}
      \pgfmathsetmacro{\hh}{.2+.81*(3*\uu^2-2*\uu^3)}
      \ifdim\yy pt>\hh pt
         \filldraw[fill=solidink!65,draw=solidink,thin] (\xx,\yy) circle (1.10pt);
      \fi
    }
   }
  \end{scope}
 }
 \node[sea] at (7.8,0) {Propagation};
 \node at (2.71,.69) {$K$};
 \node at (1.8,-2.56) {$K_*$};
 \node[accent] at (7.8,-3.25) {Blocking};
 \draw[guide] (3.37,-2.11) to (3.37,-4.38) node[below] {$b$};
 \draw[accent] (5.65,-2.45) to (5.92,-1.66) node[right] {Disjoint disks in $K\setminus K_*$};
 \draw[flow] (11.52,0) to (12.63,0) node[above] {$z$};
 \draw[flow] (11.52,-3.25) to (12.63,-3.25) node[above] {$z$};
\end{tikzpicture}
\caption{One period of $K$ (above) and $K_j$ (below), with the longitudinal scale compressed. The lower channel opens abruptly at the end of $K_*$. The centres of the disks approach all points of the remaining solid region while their doubled disks stay disjoint.}
\label{fighorn}
\end{figure}

On the quotient the part of the exterior with $z>b$ is a half-cylinder with disjoint disks removed. It admits simultaneous $L^2$ and $H^1$ extension with norms bounded independently of $m,n,j$. Indeed extend into each disk from its surrounding annulus. On the fixed annulus $1<|x|<2$ apply a bounded extension to the function minus its mean and add back the mean. By Poincar\'e's inequality the extended gradient norm is bounded by the original gradient norm times a fixed constant, and the $L^2$ norms satisfy the analogous bound. Scaling gives both estimates independently of the radius. Sum over the disjoint annuli and reflect across $z=b$. For $a=1$ the area of the passage in $a<z<b$ is at most $4m+2m=6m$ per period, by the definition of $K_*$. Since $b-a\ge2$, Theorem~\ref{blocking} gives blocking for every $K_j$ once $m$ is fixed sufficiently small, uniformly in $n$. With that $m$ choose $n$ so large that propagation occurs for $K$, as proved above, and take $M=l_n$.
\end{proof}

\subsection*{Complete and incomplete invasion}
Put $d(x)=|x_1-a_0|$ with $a_0$ as in \eqref{wallnormal}.

\begin{lemma}\label{distcomp}
Assume \eqref{wallnormal}. If $w$ is stationary and $w(x)\to1$ uniformly as $d(x)\to\infty$, then $w\equiv1$.
\end{lemma}
\begin{proof}
For any bounded smooth nondecreasing $g$ on $\R$ with bounded first two derivatives, ordinary heat comparison gives
\begin{equation}\label{dominate}
 T_r(g\circ d)\ge (T_r^0 g)\circ d\quad\text{for }r>0 ,
\end{equation}
where the right side uses line heat. To see this, let $b(r,z)=T_r^0g(z)$. Then $b_z\ge0$. Away from $d=0$, $|\nabla d|=1$, $\Delta d\ge0$ and $\partial_\nu d\le0$ on the boundary. Hence $(\partial_r-\Delta)b(r,d)=-b_z(r,d)\Delta d\le0$ and its outward derivative is nonpositive. For a direct verification across $d=0$, use $d_\epsilon=(d^2+\epsilon^2)^{1/2}$. This is convex, satisfies $\partial_\nu d_\epsilon\le0$, and $1-|\nabla d_\epsilon|^2\to0$ almost everywhere. The additional term $b_{zz}(r,d_\epsilon)(1-|\nabla d_\epsilon|^2)$ tends to zero locally in $L^1$. Passing to the weak inequality against nonnegative compactly supported tests up to the boundary proves \eqref{dominate} by \eqref{weighted}. Approximation extends it to bounded uniformly continuous nondecreasing $g$.

By \eqref{sub} the same domination holds for $P_t$. Put $U(t,x)=\phi(-d(x)-ct)$. The function $z\mapsto\phi(-z-ct)$ solves the equation on the line and is increasing. Since $G$ is increasing, applying the domination to both terms of its damped formula shows that $U$ is a mild subsolution. Take $D_1$ so that $w\ge1-\delta$ on $d\ge D_1$. On $d<D_1$ the function $U$ is at most $\delta$ at all sufficiently negative times. By \eqref{decayorder} from $a\to-\infty$ and comparison thereafter, $U\le w$ for every $t$. Taking $t\to\infty$ gives $w=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{wallcomplete}]
Under propagation, \eqref{rate} gives $v(x)\to1$ uniformly as $d(x)\to\infty$. Lemma~\ref{distcomp} proves complete invasion under \eqref{wallnormal}. Under the interval condition the segment from a boundary point to its orthogonal projection on the plane $x_1=a_0$ lies in $K$. Taking the scalar product of the displacement with the outward normal of $\Omega$ proves \eqref{wallnormal}.

For the second assertion put $a_*=M/6$, $z_*=(M/2,0)\in\R\times\R^{N-1}$, $r=|x-z_*|/a_*$ and $0<\epsilon<1/\sqrt2$. Take the compact set
\[
 K_\epsilon^*=\left\{x\in\R^N:1\le r\le2,\quad
 (r-1)(2-r)\left(1-\frac{x_1-M/2}{a_*r}\right)\ge\epsilon^2\right\}.
\]
The product has just one positive critical value, $1/2$, attained at $r=3/2$ in the negative axial direction. The boundary is therefore smooth. Each allowed angular section in the open shell is a cap containing the positive axial direction or the whole sphere, so the inner ball is connected to the exterior.

Let $R$ be as in Theorem~\ref{propagate}(i), let $e'$ be a unit vector in the transverse space and take $L_*>4R+2M+1$. Adjoin to $K_\epsilon^*$ all the closed balls of radius $a_*$ centred at $(M/2,jL_* e')$, $j=1,2,\ldots$. The balls are uniformly separated from each other and from the shell. The complement is connected, since a bounded path outside the shell can be detoured around the finitely many balls it meets, and $N\ge2$. The resulting wall is uniformly smooth for fixed $\epsilon$. A line parallel to the first axis at $y=-L_* e'$ has distance greater than $R$ from the wall. A finite segment of it gives propagation.

For this same wall use $D=B_{a_*}(z_*)$, $U=\Omega\cap\{1<r<2\}$ and $g=\min(1,\max(0,r-1))$. Since $|U|\to0$ by dominated convergence, $\lambda=(1+a_*^{-2})|U|\to0$. By Lemma~\ref{min}, its variant \eqref{localmass} and Lemma~\ref{endsw}, there exists a stationary solution $w$ satisfying \eqref{left} and $\int_D w^2\,dx\le C|U|^{\min(1,2s)}$. Here $\|g-1\|_2$ is bounded uniformly in $\epsilon$. By minimality the same bound holds for $v$. For small $\epsilon$ the bound excludes $v\equiv1$, and \eqref{damped} with positivity of the kernel gives $0<v<1$ throughout $\Om$.
\end{proof}

\subsection*{Estimates inside a chamber}

We use the cells of Theorem~\ref{chamber}. The following estimate controls the oscillation on each $D_i$ using the Neumann form of the entire domain.
\begin{lemma}\label{cellgap}
For every $h\in X$,
\begin{equation}\label{split}
 \|H^{s/2}h\|_2^2\ge\sum_{i=1}^m\lambda_i^s\int_{D_i}
                   |h-\langle h\rangle_i|^2\,dx .
\end{equation}
\end{lemma}
\begin{proof}
Spectral calculus gives
\[
 \|H^{s/2}h\|_2^2=\frac{\sin(\pi s)}{\pi}\int_0^\infty t^{-1-s}
 \inf_{b\in H^1(\Omega)}\big(\|h-b\|_2^2+t\|\nabla b\|_2^2\big)\,dt .
\]
The minimiser is $(I+tH)^{-1}h$. At frequency $\lambda$ the multiplier of the infimum is $t\lambda/(1+t\lambda)$, whose weighted integral gives $\lambda^s$. Drop the integrals outside the cells and minimise separately there. On $D_i$, after subtraction of the means, the ordinary Poincar\'e inequality gives the lower bound
\[
 \frac{t\lambda_i}{1+t\lambda_i}\int_{D_i}|h-\langle h\rangle_i|^2\,dx .
\]
This follows by minimising the squared distance to $h-\langle h\rangle_i$ plus $t\lambda_i$ times the squared norm. Integration proves \eqref{split}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{chamber}]
By \eqref{sigmacell} there exists $a_*>0$, depending only on $f,\delta_*,\mu$, such that
\begin{equation}\label{potentialcell}
 -F(r)+\mu(r-q)^2\ge a_* r^2\quad\text{for }r\in\R,\quad q\le\delta_* .
\end{equation}
Indeed, for $r\le\delta_*$ the ratio $-F(r)/r^2$ has a positive lower bound away from zero and a positive limit at zero. For $r>\delta_*$ the left side is at least $-F(r)+\mu(r-\delta_*)^2$, which is positive by \eqref{sigmacell} and grows quadratically at infinity. After decreasing $a_*$ we also have $F(1)-F(1+r)\ge a_*r^2$ on $\R$ by \eqref{pot}. We first assume \eqref{chsmall}(i).

In \eqref{energy} take the function $g$ of \eqref{mouth}. For $s>1/2$ its parameter in \eqref{connect} is $\lambda_U$. For $s\le1/2$ use the linear term from \eqref{localmass}. Since $\|g-1\|_2^2\le|D|+|U|$, we have $\lambda_s\le\lambda_U$. Set $\rho_0=\delta_*\sqrt{d_*}/2$. When $\|h\|_X\le2\rho_0$, Cauchy-Schwarz gives $|\langle h\rangle_i|\le\delta_*$. Write $V_i(h)=\int_{D_i}|h-\langle h\rangle_i|^2$. For $0<\epsilon\le\min(1/4,a_*/(4\mu))$, Lemma~\ref{cellgap} and the hypothesis $\lambda_i^s\ge2\mu$ give
\[
 \tfrac12\|H^{s/2}h\|_2^2-\mu\sum_i V_i(h)
 \ge\epsilon\|H^{s/2}h\|_2^2-2\epsilon\mu\|h\|_{L^2(D)}^2 .
\]
Combine this with \eqref{potentialcell} for $q=\langle h\rangle_i$ in each cell. The integrand on $V$ is bounded below by $a_* h^2$, and on $U$ it is bounded below by $a_* h^2-C|h|$ after decreasing $a_*$ if necessary. The linear term costs at most $\sqrt{\lambda_U}\|h\|_X$ by Lemma~\ref{affine} or \eqref{localmass}. Consequently
\[
 \mathcal J(h)\ge a_1\|h\|_X^2-C_1\sqrt{\lambda_U}\|h\|_X
 \quad\text{for }\|h\|_X\le2\rho_0,\qquad a_1=\min(\epsilon,a_*/2).
\]
Minimise over $\|h\|_X\le\rho_0$. In the splitting argument of Lemma~\ref{min} the remainders have norm at most $2\rho_0$, their linear terms tend to zero and their integrals of the absolute value on $U$ tend to zero. Thus the same inequality before estimating these two terms gives nonnegative lower limit for the remainder energies. This proves attainment. The minimiser satisfies $\|h\|_X\le C_1\sqrt{\lambda_U}/a_1<\rho_0$ when $c_*$ is sufficiently small, independently of the partition and the wall.

The first variation and the resolvent comparison following \eqref{coercive} now give a stationary $w=g+h$ with $0\le w\le1$. Since $D\cup U$ is bounded, $w-1\in L^2(\Omega)$. Lemma~\ref{endsw} gives \eqref{left} for $w$, and hence $v\le w$. As $g=0$ in $D$, the bound on $\|h\|_X$ proves the integral estimate by monotone convergence. Cauchy-Schwarz gives the mean bound after reducing $c_*$ once more. The strict upper bound on the means and positivity of the kernel in \eqref{damped} imply $v<1$ throughout $\Om$.

Suppose next that \eqref{chsmall}(ii) holds. Minimise
\[
 \mathcal I(w)=\tfrac12\|H^{s/2}(w-1)\|_2^2
 +\int_{\Omega\setminus D}\big(F(1)-F(w)\big)\,dx
 -\int_D F(w)\,dx
\]
over $w-1\in X$ with $\langle w\rangle_i\le\delta_*$ for each $i$. The competitor $g$ gives $\mathcal I(g)\le E_s$. The second estimate in \eqref{pot} and the quadratic growth of $-F$ at both infinities give $\mathcal I(w)\ge c\|w-1\|_X^2-C|D|$ for constants $c,C>0$. Hence a minimising sequence has a subsequence converging weakly in $1+X$ and almost everywhere by the local compactness used in Lemma~\ref{min}. The constraints are weakly closed. Adding $F(1)\ind_D$ to the potential integrand makes it nonnegative, so Fatou's lemma and weak lower semicontinuity give a minimiser $w$.

Apply Lemma~\ref{cellgap} to $w-1$. Since the means cancel in each difference, we obtain
\[
 E_s\ge\mathcal I(w)\ge
 \sum_{i=1}^m\int_{D_i}
 \big(-F(w)+\mu(w-\langle w\rangle_i)^2\big)\,dx
 \ge a_*\int_D w^2\,dx
\]
by \eqref{potentialcell}. If a constraint were attained, its integral would be at least $\sigma d_*$ by \eqref{sigmacell}. This contradicts \eqref{chsmall}(ii). Since there are finitely many continuous constraints, the first variation vanishes in all directions in $X$. Testing with $\mathcal S b$ for $b\in L^2(\Omega)$ gives $w-1=\mathcal S(L(w-1)+f(w))$. Thus $w=\mathcal S G(w)$, and the comparison after \eqref{coercive} yields $0\le w\le1$. By Lemma~\ref{endsw} and minimality, $v\le w$. The preceding integral bound, strict inequalities for the means and positivity of the kernel imply the conclusions as in case (i). For $s>1/2$ the identity involving $u$ follows in both cases by monotone convergence.

Finally, extend $v\ind_D$ by zero to $\R^N$. For $B_d(x)\subset D$, apply both estimates in \eqref{remote} to \eqref{mild}, bounding the contribution from outside $D$ by that from outside $B_d(x)$. Since the free heat kernel for $A_0$ has $L^2$ norm $Ct^{-N/(4s)}$ by Plancherel's theorem, we obtain
\[
 v(x)\le Ct^{-N/(4s)}\|v\|_{L^2(D)}
       +Ct d^{-2s}+t\max_{[0,1]}|f|\quad\text{for }t>0 .
\]
Taking $t=(\int_D v^2\,dx)^{2s/(N+4s)}$ gives \eqref{insideD}.
\end{proof}

\section{Reflection at and below the exponent one half}\label{lowsec}

Throughout this section $0<s\le1/2$. By Lemmas~\ref{linewave} and \ref{waveexist}, the normalised wave \eqref{wave} satisfies
\begin{equation}\label{smallder}
 0<\rho(z)=-\phi'(z)\le C(1+|z|)^{-1-2s}\quad\text{for }z\in\R .
\end{equation}
We use the mild formula for the wave from Lemma~\ref{linewave}.

\begin{lemma}\label{reflected}
There are $\varepsilon>0$ and $T>0$ with the following property. For each sufficiently negative $t_0$ the reflecting half-line solution $V$ on $x<0$ from $[\phi(x-ct_0)-\varepsilon]_+$ at time $t_0$ satisfies
\begin{equation}\label{advance}
 V(t_1,ct_1)\ge\phi(-1)-\varepsilon
\end{equation}
at a time $t_1\in(t_0,-T)$ with $t_1\to-\infty$ as $t_0\to-\infty$. One may take $2\varepsilon<\phi(-1)-\phi(0)$.
\end{lemma}
\begin{proof}
Ordinary Neumann heat on the half-line is free heat on the even extension. By \eqref{sub} and uniqueness in \eqref{mild}, the even extension of $V$ therefore solves the free line equation. Choose $B,\beta>0$ as below. For $t_0\le t\le-T$ let
\begin{equation}\label{moving}
 \begin{gathered}
 p(t)=\varepsilon e^{-\kappa(t-t_0)},\qquad
 a'(t)=\beta|t|^{-2s}-Bp(t),\qquad a(t_0)=0,\\
 w(t,x)=\phi(x-ct-a(t))-p(t),\qquad
 W(t,x)=\max\{w(t,x),w(t,-x)\}\quad\text{for }x\in\R .
 \end{gathered}
\end{equation}
The even extension in \eqref{moving} introduces a second copy of the front. Figure~\ref{figreflect} shows where the two branches contribute to the maximum.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,x=.87cm,y=2.55cm]
 \fill[region] (0,-.04) rectangle (6.68,1.02);
 \draw[->,thin] (-6.68,0) to (6.94,0) node[below] {$x$};
 \draw[guide] (0,-.04) to (0,1.08) node[above] {$x=0$};
 \draw[guide] (-3,0) to (-3,.5);
 \draw[guide] (3,0) to (3,.5);
 \draw[dim] (-3,-.11) to (3,-.11);
 \node[fill=white,inner sep=1.3pt] at (0,-.11) {$2|ct+a(t)|$};
 \draw[sea,dashed] plot[domain=0:6.65,samples=60] (\x,{.5-atan(\x+3)/180});
 \draw[accent,dashed] plot[domain=-6.65:0,samples=60] (\x,{.5-atan(3-\x)/180});
 \draw[sea,line width=1pt] plot[domain=-6.65:0,samples=65] (\x,{.5-atan(\x+3)/180});
 \draw[accent,line width=1pt] plot[domain=0:6.65,samples=65] (\x,{.5-atan(3-\x)/180});
 \node[sea] at (-4.65,1.08) {$w(t,x)+p(t)$};
 \node[accent] at (4.65,1.08) {$w(t,-x)+p(t)$};
 \draw[flow] (-3.35,.85) to (-1.68,.85);
 \draw[-{Stealth[length=1.8mm]},accent,line width=.75pt] (3.35,.85) to (1.68,.85);
\end{tikzpicture}
\caption{Reflection in the flat face of a wall. The solid curves show $W+p$ for a translate and its reflection, drawn with the profile $r\mapsto 1/2-\arctan(r)/\pi$. The part on $x>0$ contributes to the estimate on $x<0$ through the free heat kernel.}
\label{figreflect}
\end{figure}

We compare on intervals on which $|a|\le1$. On $x\le0$ we have $W=w$. Write $z=x-ct-a(t)$. Using \eqref{moving} in the free mild step of the wave with phase frozen at $a(t)$ gives
\begin{equation}\label{step}
 \begin{split}
 &w(t+h,x)-e^{-Lh}P_h^0 w(t,\cdot)(x)-hG(w(t,x))\\
 &\hspace{20mm}=h\{a'(t)\rho(z)+(\kappa+f'(\zeta))p(t)\}+o(h)
 \end{split}
\end{equation}
for $\zeta$ between $\phi(z)-p(t)$ and $\phi(z)$. Indeed the change of phase contributes $ha'(t)\rho(z)+o(h)$, and the constant perturbation contributes $h\kappa p(t)$ before the reaction difference. Uniform continuity of $\phi,\phi'$ and strong continuity of the free semigroup on bounded uniformly continuous functions make the error uniform in space and on each fixed comparison interval. For $\varepsilon\le\delta$, \eqref{ends} and the positive minimum of $\rho$ on $\{\delta\le\phi\le1-\delta\}$ allow a choice of $B$ for which the braces are at most $\beta|t|^{-2s}\rho(z)$.

For the contribution from the reflected branch, first observe that for some $b_0,h_0>0$,
\begin{equation}\label{tailbelow}
 (P_h^0\ind_{[D,\infty)})(0)\ge b_0 hD^{-2s}
 \quad\text{for }D\ge1,\quad 0<h\le h_0 .
\end{equation}
Take a nonzero smooth $0\le\chi\le1$ supported in $(1,2)$. By \eqref{gen} and \eqref{kernel}, $h^{-1}(P_h^0\chi)(0)\to-D_s\chi(0)>0$. Scaling the line kernel gives \eqref{tailbelow}. For a fixed sufficiently large $C_0$ the difference $W(t,y)-w(t,y)$ is at least $1/2$ for $y\ge2c|t|+C_0$, by the end limits of $\phi$ and $|a|\le1$. It is nonnegative elsewhere. Hence \eqref{tailbelow} gives, for $x\le0$, $t\le-T$, $T\ge1$,
\[
 e^{-Lh}P_h^0(W-w)(t,\cdot)(x)
 \ge b_1h(|t|+|x|)^{-2s}
 \quad\text{for }0<h\le h_0 .
\]
By $|x|\le|z|+c|t|+1$ and \eqref{smallder}, $|t|^{-2s}\rho(z)\le C(|t|+|x|)^{-2s}$. Choose $\beta>0$ with $C\beta<b_1$. Subtraction in \eqref{step}, and then reflection for $x\ge0$, yield
\[
 W(t+h,\cdot)\le e^{-Lh}P_h^0W(t,\cdot)+hG(W(t,\cdot))+o(h) .
\]
The bound includes $x=0$ because each step was computed using a single smooth branch there. For the solution from the even initial function the same formula holds with equality up to $o(h)$, uniformly on fixed intervals by the mild formula and uniform continuity. Thus the positive supremum of $W-V$ at $t+h$ is bounded by $1+h\Lip(G)$ times its value at $t$, plus $o(h)$. Equal subdivisions and the initial order yield $W\le V$.

Fix $\varepsilon>0$ so small that $\varepsilon\le\delta$, $B\varepsilon/\kappa<1$ and $2\varepsilon<\phi(-1)-\phi(0)$. Then $a\ge-B\varepsilon/\kappa>-1$. Since $\int_{t_0}^{-T}|t|^{-2s}\,dt\to\infty$ as $t_0\to-\infty$ for each fixed $T\ge1$, the first time $t_1$ with $a(t_1)=1$ exists for sufficiently negative $t_0$ and tends to $-\infty$. Evaluating at $x=ct_1$ proves \eqref{advance}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{obstruction}]
Take $\varepsilon_*=\varepsilon$ from Lemma~\ref{reflected}. If the upper limit were smaller, then $|U(t,x)-\phi(x_1-ct)|\le\varepsilon$ throughout the domain for all sufficiently negative $t$. Fix $t_0<t_1$ as in that lemma with both times in this range. Translate $\Omega$ by $(0,-y_j)$ with $|y_j|\to\infty$. On the translated domains start solutions at $t_0$ from $[\phi(x_1-ct_0)-\varepsilon]_+$ on the left of $x_1=0$ and zero elsewhere. They are bounded above by the corresponding translates of $U$.

On each fixed left half-ball the translated domains have the flat reflecting face $x_1=0$ for all large $j$, by \eqref{solid}. At each fixed later time the new solutions converge locally uniformly on $x_1<0$ to $V(t,x_1)$. To verify this, first compare ordinary heat from uniformly bounded data with half-space heat from the restriction of the same data. On a left half-ball of radius $R$ their difference at ordinary time $r$ is bounded in absolute value by
\[
 C(|x|^2+2Nr)/R^2\quad\text{for } |x|<R,\ x_1<0 .
\]
This follows from heat comparison on the half-ball since the barrier has zero normal derivative on the face. For inputs converging locally uniformly on the open left half-space, the reflected Gaussian integrals converge on compact sets by bounded convergence. First let $j\to\infty$, then $R\to\infty$, and subordinate using the supremum bound. The same convergence passes through each Picard iterate at fixed elapsed time. Uniform convergence of the iteration on $[t_0,t_1]$ proves the assertion.

At $x_1=ct_1$ comparison and the uniform upper bound give $V(t_1,ct_1)\le\phi(0)+\varepsilon$. This contradicts \eqref{advance} and the choice of $\varepsilon$.
\end{proof}

At $s=1/2$ an explicit example is available. For $c>0$ put
\[
 \phi_0(z)=\tfrac12-\pi^{-1}\arctan z,\qquad
 f(r)=\pi^{-1}\big(c\sin^2(\pi r)-\sin(\pi r)\cos(\pi r)\big)
 \quad\text{for }z\in\R,\quad 0\le r\le1 .
\]
The line Poisson kernel gives $P_t^0\phi_0(z)=\phi_0(z/(1+t))$, as is seen by differentiating in $z$ and using the semigroup law. Thus $D_{1/2}\phi_0=z\phi_0'$. Direct substitution gives \eqref{wave} with $\theta=\phi_0(c)$ and $\phi(z)=\phi_0(z+c)$. Indeed $f'(0)=f'(1)=-1$, $f'(\theta)=1$ and $\int_0^1 f=c/(2\pi)$. The single opening constructed in Section~\ref{sec:block} satisfies \eqref{solid}, so \eqref{pastgap} applies to this explicit wave.


\begin{thebibliography}{99}
\bibitem{AF} R. A. Adams and J. J. F. Fournier, \emph{Sobolev Spaces}, 2nd ed., Academic Press, 2003.
\bibitem{BBC} H. Berestycki, J. Bouhours and G. Chapuisat, Front blocking and propagation in cylinders with varying cross section, \emph{Calc. Var. Partial Differential Equations} \textbf{55} (2016), Paper No. 44.
\bibitem{BHM} H. Berestycki, F. Hamel and H. Matano, Bistable traveling waves around an obstacle, \emph{Comm. Pure Appl. Math.} \textbf{62} (2009), 729-788, \href{https://doi.org/10.1002/cpa.20275}{doi:10.1002/cpa.20275}.
\bibitem{Wall} H. Berestycki, F. Hamel and H. Matano, Front propagation through a perforated wall, \emph{Comm. Pure Appl. Math.} (2026), e70051, \href{https://doi.org/10.1002/cpa.70051}{doi:10.1002/cpa.70051}.
\bibitem{BL} J. Bergh and J. L\"ofstr\"om, \emph{Interpolation Spaces. An Introduction}, Grundlehren Math. Wiss. \textbf{223}, Springer, 1976.
\bibitem{BC} J. Brasseur and J. Coville, Propagation phenomena with nonlocal diffusion in presence of an obstacle, \emph{J. Dynam. Differential Equations} \textbf{35} (2023), 237-301.
\bibitem{CS} L. A. Caffarelli and P. R. Stinga, Fractional elliptic equations, Caccioppoli estimates and regularity, \emph{Ann. Inst. H. Poincar\'e C Anal. Non Lin\'eaire} \textbf{33} (2016), 767-807.
\bibitem{Cov} J. Coville, A note on Liouville type results for a fractional obstacle problem, in \emph{2018 MATRIX Annals}, Springer, 2020, 215-228.
\bibitem{FS} M. Fazly and Y. Sire, Symmetry properties for solutions of nonlocal equations involving nonlinear operators, \emph{Ann. Inst. H. Poincar\'e C Anal. Non Lin\'eaire} \textbf{36} (2019), 523-543.
\bibitem{Gr} G. Grubb, Regularity of spectral fractional Dirichlet and Neumann problems, \emph{Math. Nachr.} \textbf{289} (2016), 831-844.
\bibitem{GZ} C. Gui and M. Zhao, Traveling wave solutions of Allen-Cahn equation with a fractional Laplacian, \emph{Ann. Inst. H. Poincar\'e C Anal. Non Lin\'eaire} \textbf{32} (2015), 785-812.
\bibitem{LSU} O. A. Ladyzhenskaya, V. A. Solonnikov and N. N. Ural'tseva, \emph{Linear and Quasilinear Equations of Parabolic Type}, Translations of Mathematical Monographs \textbf{23}, American Mathematical Society, 1968.
\bibitem{LWWW} Y. Liu, K. Wang, J. Wei and K. Wu, On Dancer's conjecture for stable solutions with sign-changing nonlinearity, \emph{Proc. Amer. Math. Soc.} \textbf{152} (2024), 3485-3497.
\bibitem{Mat} H. Matano, Asymptotic behavior and stability of solutions of semilinear diffusion equations, \emph{Publ. Res. Inst. Math. Sci.} \textbf{15} (1979), 401-454.
\bibitem{Ouh} E. M. Ouhabaz, \emph{Analysis of Heat Equations on Domains}, London Math. Soc. Monographs \textbf{31}, Princeton University Press, 2005.
\bibitem{QLS} S.-X. Qiao, W.-T. Li and J.-W. Sun, Propagation phenomena for nonlocal dispersal equations in exterior domains, \emph{J. Dynam. Differential Equations} \textbf{35} (2023), 1099-1131.
\bibitem{SSV} R. L. Schilling, R. Song and Z. Vondra\v cek, \emph{Bernstein Functions. Theory and Applications}, 2nd ed., De Gruyter Studies in Mathematics \textbf{37}, De Gruyter, 2012.
\bibitem{ShengB} W.-J. Sheng, Ignition fronts through perforated walls: dimensional effects, blocking and complete invasion, \href{https://arxiv.org/abs/2612.16037}{arXiv:2612.16037} (2026).
\bibitem{CompC} \emph{Bistable fronts around a compact obstacle with spectral fractional diffusion}, companion manuscript, 2027.
\end{thebibliography}
\end{document}